\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\definecolor{ink}{RGB}{22,59,89}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Sharp moment requirements for binary prediction with optional batch observations},pdfauthor={Atsuo Sadahiro}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}\newcommand{\PP}{\mathcal P}
\newcommand{\cstar}{c_*}
\begin{document}
\begin{center}
{\bfseries\Large\color{ink} Sharp moment requirements for binary\\[4pt]prediction with optional batch observations\par}
\medskip
{\large Atsuo Sadahiro}\quad\href{https://orcid.org/0009-0007-0245-0426}{0009-0007-0245-0426}\\[3pt]
{\small Version 1.0.0}
\end{center}
\begin{abstract}
A predictor knows the first $n-1$ moments of a prior and may buy
one batch before predicting a binary outcome. The oracle knows the
prior and faces the same choice. For paired Bernoulli observations
we characterize when worst-case regret is bounded by an inverse
signal width for every fixed admissible signal, uniformly over batch
sizes. The critical width parameter is
$c_*(\log n-\tfrac52\log\log n)$ at fixed interior prices and
$c_f(\log n-3\log\log n)$ at zero price, up to bounded shifts.
The two corrections reflect purchase and classification errors.
We also determine the sharp subsequential logarithmic growth when
the criterion fails and give matching local bounds for a constructed
signal along a subsequence.
\end{abstract}

\section{Decision problem and main results}
The unknown prior $P$ governs a single latent parameter $x\in[-1,1]$. We predict an independent binary outcome with success probability $(1+x)/2$ under unit misclassification loss. Before predicting we may pay $C\in[0,1/2]$ for a batch of $h$ pairs
\[
 Y_i\sim{\rm Bern}(x^2),\qquad Z_i\sim{\rm Bern}((1+g(x))/2).
\]
All trials are independent given $x$. The batch size is known before the decision. The signal $g:[-1,1]\to[-1,1]$ is continuous, odd and nondecreasing. Throughout, $d\ge1$ and the first $d$ raw moments $m_d(P)$ of the prior $P$ are supplied exactly. Write $L_h(P,\pi)$ for expected loss including cost, and $V_h(P)$ for its minimum given $P$. We study
\begin{equation}\label{risk}
 R_d^{(C)}(g)=\sup_{h\ge1}\sup_{m\ {\rm feasible}}\inf_\pi
 \sup_{P:m_d(P)=m}\big[L_h(P,\pi)-V_h(P)\big].
\end{equation}
A policy $\pi$ must serve all priors with the same supplied moments.
The oracle knows $P$ and faces the same price and batch size. Both
must act without observing $x$. For each $h$, randomized policies
mix a finite set of pure rules.

\paragraph{Inverse signal width.}
The price is known and may vary with the moment budget. For the
rate results require $g\in C^1$, $g(u)\le u$ for $u\ge0$, and $\beta(\theta)=\arcsin g(\cos\theta)\in C^1$ with $|\beta'|\le1$. Assume that for some finite $A_g$ and all real $\theta,t$,
\begin{equation}\label{W}
 |\cos(\theta+t)|\,|\beta(\theta+t)-\beta(\theta)-t\beta'(\theta)|\le A_gt^2 .
\end{equation}
Call this class $\mathcal G$. Put $n=d+1$, $L=\log n$, $\delta=L/n$ and
$t_q=\max\{u\in[0,1]:g(u)\le q/n\}$, with natural logarithms.

For $|x|>t_q$, the sign mean has magnitude greater than $q/n$. The question is which choices of $q$ guarantee
regret of order at most $t_q$ for each fixed signal.

\paragraph{Two constants.} For $0<k<1$ put
\[
 X_k=\tan(\pi k/2),\quad U_k=X_k+\pi(1-k)/2,\qquad
 d(k)=\sqrt{2U_k/(\pi k(1-k))}.
\]
Let $k_0$ minimize $d(k)$ on $(0,1)$ and write
$\cstar=d(k_0)\simeq2.099139$. Define
\[
 c_f=\min_{0<b<1}\sqrt{U_{(1+b)/2}/(\pi b(1-b))}.
\]
Here $c_f\simeq1.790627$. Section \ref{allsec} verifies the minimizers.

\clearpage
\subsection{A criterion for every price sequence}
\begin{theorem}\label{all}
Fix any sequences $0\le C=C_n\le1/2$, $q=q(n)\ge0$. The bound
$R_{n-1}^{(C)}(g)=O(t_q)$ holds for every fixed $g\in\mathcal G$, with constants allowed to depend on the signal and the sequences, if and only if
\begin{equation}\label{single}
 n(1-2C)\max\left\{
 \frac{e^{-q/c_f}}{(1+q)^2},\
 \frac{\min_{k_0\le k\le1/2} C^k e^{-q/d(k)}}{(1+q)^{3/2}}
 \right\}=O(q).
\end{equation}
At $q=0$ the inequality requires a zero left side eventually on those indices.
\end{theorem}

The first term in the maximum controls classification after observing
the batch. The second controls the decision to buy. At zero cost
the purchase term vanishes. At price $1/2$ the risk is zero.
As $C$ approaches $1/2$, the effective size $n(1-2C)$ can stay bounded even while the number of supplied moments diverges.

\paragraph{Reading the criterion.}
Let $L=\log n$. In the first two rows the condition is $q\ge Q-O(1)$, where $Q$ is the threshold shown. The last row gives the condition directly.
\begin{center}
\renewcommand{\arraystretch}{1.38}
\begin{tabular}{@{}ll@{}}
\hline
\textbf{Price regime}&\textbf{Threshold or condition}\\
\hline
$C=0$ & $c_f(L-3\log L)$\\
$0<C_-\le C\le C_+<1/2$ & $\cstar(L-\tfrac52\log L)$\\
$1/4\le C\le1/2$ & $n(1-2C)=O(q(1+q)^{3/2}e^{q/\cstar})$\\
\hline
\end{tabular}
\end{center}
For prices tending to zero, either term may dominate.
Section \ref{allsec} reduces \eqref{single} to two scalar thresholds.

\subsection{Growth when the criterion fails}
For $q>0$ let $\Psi_n$ be the left side of \eqref{single} divided
by $q$, and set $W_n(g)=R_{n-1}^{(C)}(g)/t_q$. Then
Theorem \ref{all} gives the criterion $\Psi_n=O(1)$.

\begin{theorem}\label{positiveall}
For any sequences $q_n>0$ and $0\le C_n\le1/2$, every fixed $g\in\mathcal G$ satisfies
$W_n(g)=O_g(1+\Psi_n)$. On any infinite index set on which
$\Psi_n\to\infty$,
\[
 W_n(g)/\Psi_n\to0 .
\]
Yet for any countable list of positive sequences $B_n^{(j)}\to\infty$
on that set, there are one fixed signal positive on $(0,1]$ and
one subsequence in the set on which
\[
 B_n^{(j)} W_n(g)/\Psi_n\to\infty
 \quad\text{for every fixed }j,\qquad
 \frac{\log(1+W_n(g))}{\log\Psi_n}\to1 .
\]
One signal may serve a prescribed countable family of such problems,
with a separate subsequence for each.
\end{theorem}

When $\Psi_n$ diverges, the ratio $W_n/\Psi_n$ tends to zero for each fixed signal. Across signals this convergence can be arbitrarily slow.
The witness may depend on the sequences. Theorem \ref{nolist}
shows what fails if the signals are chosen first.
When $q=0$ use \eqref{single} directly.

\clearpage
\subsection{Interior prices and the risk floor}
The interior case gives a useful way to see the precision of the
threshold. The constant $\cstar$ has an equivalent scalar description.
For $0<X<1$ write $u=\arctan(1/X)$ and $\lambda=2u/\pi-1/2$. Define $X$ by
\begin{equation}\label{root}
 X^2(1-4\lambda^2)=16\lambda(X+u)/\pi,\qquad
 \cstar=X/\sqrt{2\lambda}.
\end{equation}
The left ratio $X^2/(X+u)$ increases from zero while $16\lambda/[\pi(1-4\lambda^2)]$ decreases from infinity to zero. Numerically $X\approx0.796184$ and $\cstar\approx2.099139$.

\begin{theorem}\label{threshold}
Fix $0<C_- \le C_+<1/2$. For any price sequence $C_n\in[C_-,C_+]$ and any nonnegative sequence $q(n)$ the following assertions are equivalent.
\begin{enumerate}
\item For every $g\in\mathcal G$, $R_{n-1}^{(C_n)}(g)=O_{g,q}(t_{q(n)})$.
\item $\displaystyle\sup_{n\ge3}\{L-\tfrac52\log L-q(n)/\cstar\}<\infty$.
\end{enumerate}
\end{theorem}
\begin{corollary}\label{logcor}
Under the price hypothesis of Theorem \ref{threshold}, for $q(n)=\cstar(L-\alpha\log L)$ eventually, the bound holds for every signal in $\mathcal G$ exactly when $\alpha\le5/2$.
\end{corollary}
The sufficiency estimate of Theorem \ref{threshold} is uniform over prices in $[0,1/2]$. If the sequence condition fails, one signal and one subsequence give a lower bound simultaneously for all prices in $[C_-,C_+]$. The priors used to witness this bound can depend on the price. At price $1/2$ immediate prediction is always optimal. At zero price the purchase decision cannot create a strict preference for immediate prediction. The result does not assert an asymptotic equivalent for the risk of each fixed signal.

\paragraph{A signal with a zero interval.}
For the next result we need only continuity, oddness and monotonicity
as in the observation model. Fix the price $C$. Even an arbitrarily
large batch cannot reveal the sign where $g$ vanishes.

\begin{theorem}\label{floor}
Let $a=\max\{u\in[0,1]:g(u)=0\}$. For every $d$,
\[
 R_d^{(C)}(g)\ge (1/2-C)a,\qquad
 \lim_{d\to\infty}R_d^{(C)}(g)=(1/2-C)a.
\]
For $a=1$ equality holds for every $d$.
\end{theorem}

The order of the supremum over $h$ and the limit in $d$ matters.
For each fixed batch the excess tends to zero. Section 8 gives an
exact finite benchmark: for a polynomial signal of degree $r$ with
$g(1)>2C$, zero regret at batch size $h$ holds exactly when at least
$1+h(2+r)$ moments are supplied.

\paragraph{Notation.}
Unless a different scale is specified, $L=\log n$ and $\delta=L/n$.
A subscript on $O$ or $\lesssim$ indicates allowed dependence.
We use $\log 0=-\infty$ in logarithms of risks.
The symbols $p_0$ and $C$ both denote the observation price,
with $p_0$ used when $C$ denotes a generic constant.

\clearpage
\subsection{Proof strategy and relation to prior work}
\paragraph{Why the logarithmic corrections differ.}
An oracle with the prior can gain in two ways. It may make a
different purchase decision, or classify differently on a particular
observation. When purchase is free, only the second gain matters.
In that case the two decisions must disagree on the same observation,
which restricts the relevant sign counts to a narrow interval.

At an interior price the main upper estimate has order
$L^{-3/2}e^{-q/\cstar}$ near the threshold. The three half-powers
come from an integral, a sign tail and a sum over nearby magnitude
counts. The disagreement restriction for classification changes the
corresponding expression to $L^{-2}e^{-q/c_f}$. Equating each
expression to the reference scale $L/n$ gives the two logarithmic
corrections on page \pageref{all}. The lower construction must
preserve these powers after matching the supplied moments exactly.

\paragraph{Where the proofs are.}
Section 2 proves Theorem \ref{floor}. Sections 3--7 prove
Theorem \ref{threshold}: approximation controls the variation across
a moment class, and two priors in one class force opposite purchase
decisions. Sections 9--12 prove Theorem \ref{all} by separating
the two ends of the price range. Appendices \ref{audit}--\ref{bins}
supply analytic estimates and Appendix \ref{auditmix} gives the
finite mixture inequality. Appendices \ref{rescale} and \ref{tiny}
prove Theorem \ref{positiveall} by rescaling the likelihood estimates
and then treating small width parameters. Appendix \ref{testfamily}
explains why a fixed test list cannot suffice. For a sharper local
bound see Theorem \ref{localpricebound} and Corollary \ref{localcoef}:
the purchase term depends on the price relative to the width of
the weak-signal region.

\paragraph{What the observation law identifies.}
Skibinsky \cite{sk} estimates a coin probability given prior moments.
Li and Yang \cite[Remark 4.10]{ly} distinguish his criterion from
subtracting each prior's own Bayes risk inside the supremum, as in
\eqref{risk}. For constant maps they determine the exponential base
of identification regret under Brier loss \cite[Theorem 4.8]{ly}.
There the label count determines the available moments. Here the
moment budget $d$ and batch size $h$ vary independently.
For polynomial $g$ of degree $r$, $h(2+r)$ moments determine the
entire batch law, yet two priors sharing it can require opposite
predictions in a cell even when both strictly prefer buying
(Section 8, $g(1)>2C$).

\paragraph{Buying information.}
Sadler \cite{sadler} studies the value of information under minimax
regret. Adusumilli \cite{adu} treats sequential sampling and
Epanomeritakis and Viviano \cite{ev} compare immediate action with
waiting for an experiment. Here both parties can decline the same
batch. Theorem \ref{all} separates the cost of choosing whether to
buy from that of classifying after purchase, uniformly over $h$.
Theorem \ref{positiveall} quantifies failure with one fixed signal
along a subsequence.

Related settings include moment-constrained priors \cite{ql},
empirical Bayes regret \cite{pw}, compound binomial estimation
\cite{cl}, ordinary Bernoulli posterior moments \cite{her}, and
robust prediction and treatment choice \cite{cms,af}.

We use polynomial approximation and moment matching \cite{wy}. Paired binomial observations also occur in population estimation \cite{vkk}. Here their probabilities lie on a specified curve. We draw on discretization of logarithmic potentials \cite{bh}, requiring control on the circle and a shifted contour with a gain depending on a second likelihood center.

\section{The limiting risk and the zero interval}
\begin{proof}[Proof of Theorem \ref{floor}]
For the lower bound take $a>0$. Set $r=\lceil d/2\rceil$ and choose $r+1$ distinct magnitudes $u_i\in(a-\eta,a)$ for $0<\eta<a$. Put
\[
 w_i=\left[u_i\prod_{j\ne i}(u_i^2-u_j^2)\right]^{-1}.
\]
Give $\operatorname{sign}(w_i)u_i$ mass proportional to $|w_i|$ and denote the resulting law by $Q_+$. Let $Q_-$ be its reflection. Interpolating $z^k$ at $u_i^2$ and comparing leading coefficients gives $\sum_i w_i u_i^{2k+1}=0$ for $0\le k<r$. Thus the moments agree and the common mean is zero. Write $U_0=\E_{Q_+}|x|$.

For $a<1$ use $P_\pm=2C(\delta_{-1}+\delta_1)/2+(1-2C)Q_\pm$. Under their equal mixture the interior signs are unobservable and fair even conditional on the magnitude. Purchase therefore costs at least $C+(1-2C)/2=1/2$ including errors. Under each separate law, the sample mean of $Y$ identifies the magnitude in the limit. This determines the interior sign, and $g(1)>0$ separates the endpoints via $Z$. Thus $V_h(P_\pm)\to1/2-(1/2-C)U_0$. For any common policy the average excess is at least the Bayes risk of the mixture minus the average Bayes risk. Take $h\to\infty$ and then $\eta\downarrow0$. If $a=1$, use $Q_\pm$ alone. The limiting gap is $(U_0/2-C)_+$. Immediate prediction always has regret at most $1/2-C$.

For the upper bound let $a<b<1$ and fix a cutoff $h_0$. For $h\le h_0$ all pure conditional losses form a finite set of continuous functions. Approximate each by a polynomial of degree $d$ and minimize its known expectation. The regret is at most twice the largest uniform error, which tends to zero by Bernstein approximation. In particular, for $U=\E|x|$ we obtain $|\widehat U-U|\le e=d^{-1/2}$ by using $\E[|2J/d-1|\mid x]$ with $J\sim{\rm Bin}(d,(1+x)/2)$.

Let $T=2C+|\E x|$. If $T\ge1$, answer immediately. Otherwise for $h>h_0$ answer immediately when $\widehat U-e\le b+(1-b)T$. The gain from buying is at most $(U-T)_+/2$ by revealing $x$ after purchase. Thus this rule incurs excess at most $b(1-T)/2+e$ on the immediate branch. On the other branch $U>b+(1-b)T$. Buy and use the majority sign $D$ of $2Z_i-1$, breaking ties fairly. Its conditional sign accuracy is at least $1/2$ by monotonicity, with error at most $1/(h g(b)^2)$ outside $[-b,b]$ by Chebyshev's inequality. Since $u{\bf1}_{u>b}\ge(u-b)/(1-b)$ on $[0,1]$,
\[
 \E[xD]\ge (U-b)/(1-b)-2/(h g(b)^2).
\]
The excess is at most $(U-\E[xD])/2\le b(1-T)/2+1/(h_0g(b)^2)$. Take $d\to\infty$, $h_0\to\infty$ and $b\downarrow a$ in that order.
\end{proof}

\section{Optimizing the purchase exponent}
For $H>0$, $R\ge0$, let $F_R(z)=(R-2Hz^2)_+$, $T=\sqrt{R/(2H)}$, and $P_y(z)=y/[\pi(z^2+y^2)]$. Define
\[
 P(H,R)=\max_{y\ge0}\{y-2Hy^2+(P_y*F_R)(0)\},
\]
using the boundary value at zero. The derivative in $y$ is $1-8H(T+y\arctan(y/T))/\pi$, by integration. Hence $P=R$ for $R\ge R_0=\pi^2/(32H)$ and $P>R$ below that point. It is nondecreasing and 1-Lipschitz in $R$.

\begin{lemma}\label{var}
For $c>0$, $B=Hc^2/2$ and $s=c/\cstar$,
\[
 \inf_{H,R}\{J_c=B+P(H,R)-R/2+R^2/(16B)\}=s.
\]
The same lower bound holds with the maximum evaluated at $y=s$.
\end{lemma}
\begin{proof}
Take $c=\cstar$, $H_*=\pi/[8(X+u)]$, $R_*=2H_*X^2$. The maximizing height is 1. Fixing this height gives a convex function of $(H,R)$ by convexity of the positive part and of $R^2/H$. Its two derivatives in $R,H$ at this point are
\[
 1-2u/\pi-1/2+\lambda,\qquad
 \cstar^2(1-4\lambda^2)/2-4(X+u)/\pi,
\]
both zero by \eqref{root}. Subtracting 1 gives a homogeneous function of degree one, hence zero at the stationary point. Scaling $(H,R,y)$ to $(H/s,sR,sy)$ multiplies the objective by $s$.
\end{proof}

\section{Reduction to intermediate batches}
By monotonicity take $q=\cstar(L-\frac52\log L-C_0)$ for fixed $C_0\ge0$, $c=q/L$, $s=c/\cstar$, $t=t_q\ge c\delta$, $H=hL/n^2$. Eventually $2.09\le c\le\cstar$. In Sections 4--7 write $p_0$ for the price and use $C$ for generic constants in estimates. Positive zero intervals are trivial here. Assume $g(u)>0$ for $u>0$.

It suffices to bound the oscillation of $V_h$ on a moment class. For any finite mixture of priors in the class, the minimum average excess equals the Bayes risk of the mixture less the average of the individual values, hence is at most this oscillation. Finite minimax and the finite intersection property of the compact policy simplex give the assertion. The immediate value is common, and taking the minimum with that value contracts differences. Adding the same price to both purchase losses leaves their difference unchanged. Hence the entire sufficiency argument is uniform in $p_0$.

\paragraph{Small batches.}
For $H\le.09$ fix a terminal prediction and write its expected sign as $F(\theta,z)$ for probabilities $\cos^2\theta,(1+\sin z)/2$. Its purchase loss is $p_0+1/2-\E f/2$, with $f(\theta)=\cos\theta F(\theta,\beta(\theta))$. The sign score has second moment one per trial in the interior, giving $|\partial_z F|\le\sqrt h$ by Cauchy--Schwarz and continuity. Summing absolute probabilities gives
$|F(\theta+iy,z+iv)|\le\cosh(2y)^h\cosh(v)^h$.
Take a smooth even cutoff $\chi$ equal to one on $[-r,r]$, $r=.96$, supported on $[-1,1]$. Convolve $f$ with the real-line kernel of multiplier $\chi(\omega/d)$. The result is even of degree at most $d$. Inside the convolution replace $\beta(\theta+t)$ by its tangent at $\theta$. By \eqref{W} the error is $O_g(\sqrt h/d^2)$ since the kernel has absolute second moment $O(d^{-2})$. The tangent expression is a finite exponential sum in $t$ with real frequencies. To extract its positive discarded frequencies, shift down by $iy$ and use multiplier $\mathbf1_{v>0}(1-\chi(v))e^{-dyv}$, $v=\omega/d$. For $dy\ge1$ the inverse kernel has absolute integral $O((1+dy)^2e^{-rdy})$ by integrating twice by parts and using the direct bound near zero. Reflect for negative frequencies. Taking $y=rL/(5\cdot .09n)$ bounds the remaining error by
$O(L^2\exp(-rdy+y+5hy^2/2))=o(n^{-1})$ since $r^2/.9>1$. Uniform approximation of every fixed policy gives oscillation $O_g(1/n)$.

\paragraph{Large batches and localization.}
With $K=\sum Y_i$, $S=\sum(2Z_i-1)$, define $U^\pm_\mu(k,l)$ by integrating $|x|\Pr_x(K=k,S=l)$ over the respective signs under prior $\mu$. The optimal purchase loss is
\begin{equation}\label{buy}
 A_h(\mu)=p_0+1/2-\E_\mu |x|/2+\sum_{k,l}\min(U^+_\mu,U^-_\mu).
\end{equation}
The first two terms have oscillation $O(1/n)$ by truncating the Fourier series of $|\cos\theta|$, whose coefficients are $O(j^{-2})$. For $H\ge.46$ the sum is at most $t+n^{-Hc^2/2}$ by using the sample sign and Hoeffding's bound. This suffices since $.46(2.09)^2/2>1$.

Henceforth $.09\le H\le.46$. Write $u_k=\sqrt{k/h}$, $\theta_k=\arccos u_k$, $r_k$ for circular distance to the four points $\pm\theta_k,\pi\pm\theta_k$, and $p_k(\theta)=\Pr_{\cos\theta}(K=k)$, $m_k=p_k(\theta_k)$. Restrict each integral to $r_k\le100\delta$. Indeed $p_k\le e^{-hr_k^2}$ by the relative entropy bound and the square-root affinity $\cos r_k$ (apply Jensen to the log likelihood ratio). The discarded sum is $O(n^{-100})$. For $|l|>100n$ the wrong sample sign has total probability at most $e^{-10000n^2/(2h)}$.

For $u_k<n^{-.98}$ the sample sign costs at most $t+O(n^{-.98-Hc^2/2})$ in total, by separating $|x|\le t$. For $u_k>1/4$ the local signal is bounded away from zero. If $g(u_k)<c\delta$ then $|x|\le t+100\delta$. In the remaining range put $u=u_k$. We have
\[
 |g'(u)|\le C_g\sqrt{g(u)/u},\qquad
 g(|x|)=g(u)+g'(u)(|x|-u)+O_g(\delta^2/u).
\]
For the first bound take an angular step of length $\sqrt{ug(u)}/4$ in the direction decreasing the tangent of $\beta$. The new cosine stays above $3u/4$, so nonnegativity and \eqref{W} bound the slope. The second follows by composition with sine and the local inverse cosine. Thus $g(|x|)/g(u)=1+o(1)$ uniformly. If $g(u)>10\delta$, the sample sign costs $O(n^{-4})$ in total. We retain
\begin{equation}\label{range}
 n^{-.98}\le u_k\le1/4,\qquad c\le a_k=g(u_k)/\delta\le10.
\end{equation}

\section{Weighted approximation at two nearby centers}
\begin{lemma}\label{two}
For sufficiently large $n$ with $.09\le H\le.46$, take $k,j$ in \eqref{range}, $d_0=|\theta_j-\theta_k|/\delta\le.04$, and $.04\le R\le R_j\le R_0-.01$. At each of the four centers use signed angular displacement $\delta z$ toward its corresponding $j$ center. Set
\[
 \phi(z)=(1-((z-.12)/.04)^2)_+^3,\qquad
 f=L(F_R(z)+10^{-5}d_0\phi(z))
\]
on the four disjoint supports and zero elsewhere. On the added support $f\le LF_{R_j}(z-d_0)$. There is a real even trigonometric polynomial $Q$ of degree at most $D=n-2-\lfloor n^{.99}\rfloor$ such that, with $\zeta=3.8\cdot10^{-8}$,
\begin{equation}\label{local}
 |p_k-Q|\le C m_k L^{-1/2}n^{-P(H,R)}
 e^{-\zeta Ld_0}(1+r_k/\delta)^{-12}e^f .
\end{equation}
For $0\le R<.04$ the estimate holds with $j=k$ and no addition. At $R=0$ interpret the derivative in Section 3 by continuity.
\end{lemma}
\begin{proof}
On $[.08,.16]$, $R-2Hz^2>0$ when $R\ge.04$, and the difference of the two parabolas is at least $2Hd_0(2z-d_0)\ge.0216d_0$. For $j=k$ the displacement orientation is immaterial. The supports separate since $T<4.4$ and $u_k/\delta\to\infty$. As $\|\phi''\|_\infty\le3750$, we have $\operatorname{Lip}(f)=O(n)$ and $f''\ge-2n^2/L$ in distributions, including positive jumps of the derivative.

\paragraph{Placing the roots.}
Let $\Lambda$ have circular multiplier $|l|$ and $\PP_v=e^{-v\Lambda}$. The real-line transform of $F_R$ is
\[
 \frac{4H}{\pi}\left(2T-z\log\left|\frac{z+T}{z-T}\right|\right)\le8HT/\pi
\]
by integrating $F_R'(t)/[\pi(z-t)]$ in principal value. For $R=0$ the transform is zero. On the circle replace $1/(\pi t)$ by $\cot(t/2)/(2\pi)$ in the derivative convolution. On each support the error is $O(L\delta)$ and other supports contribute nonpositively by the difference formula. The endpoint singularities are integrable. Since $8HT/\pi=\sqrt{R/R_0}<.999$, the base contribution is at most $.9991n$ eventually. For the addition $a=f-LF_R(r_k/\delta)$ use
\[
 \Lambda a(\theta)=\frac1{4\pi}\int_0^\pi
 \frac{2a(\theta)-a(\theta+t)-a(\theta-t)}{\sin^2(t/2)}\,dt .
\]
Splitting at $.04\delta$ and bounding the numerator by $\min(\|a''\|_\infty t^2,4\|a\|_\infty)$ gives at most $10^{-5}d_0n(\pi/4)(3750\cdot.04+4/.04)$. Thus $\Lambda f\le.99925n$ almost everywhere.

Set $b=1/n$, $m=\lfloor1.9995n\rfloor$, $g_b=(3\PP_b-2\PP_{2b})f$. The smooth density $\sigma=m-2\Lambda g_b$ relative to circular probability measure has mass $m$ and exceeds $.0008n$ eventually, since
\[
 \Lambda g_b=\PP_b\Lambda f+2\int_b^{2b}\PP_v(-f'')\,dv
 \le .99925n+4n/L .
\]
Divide it into consecutive unit masses with angular centroids $\gamma_i$ and set
$W(z)=e^{\bar f}\prod_{i=1}^m(1-e^{-b-i(z-\gamma_i)})$, where $\bar f$ denotes the mean. For $0\le v\le3\delta$,
\begin{equation}\label{weight}
 \log|W(\theta-iv)|=\PP_{v+b}g_b(\theta)+O(1)=\PP_v f(\theta)+O(1).
\end{equation}
Indeed the continuous integral uses nonconstant Fourier coefficients $-e^{-(v+b)|l|}/(2|l|)$ of the logarithmic kernel. Centroids cancel the linear errors. Each cell has length $O(b)$ and the second derivative is bounded by $C/((v+b)^2+r^2)$ at circular distance $r$. This bound varies by a bounded factor within each cell, giving summed error $O(1/[n(v+b)])$. For the second equality, $3P_{2b}-2P_{3b}$ is a positive probability kernel with absolute first moment $(12b/\pi)\log(3/2)$, by direct integration. Periodize it and use the Lipschitz bound.

Appendix \ref{roots} gives a quantitative version of \eqref{weight}, a
finite example where positivity fails for $b=1/n$, and the exact frequency
budget for the projection below.

\paragraph{Shifting the contour.}
Put $\rho=8HT/\pi\le.999$. Even allowing $H\le.63$ as in Section 11,
the maximizing height satisfies $.019<y\le3$. Indeed
$y\arctan(y/T)=\pi(1-\rho)/(8H)$ gives $y\ge1/(8H)$
for $\rho\le1/2$, and otherwise
$y\ge\pi\sqrt{\rho(1-\rho)}/(8H)$ by $\arctan t\le t$.
For the upper bound use $T+y\arctan(y/T)\ge\pi y/2$.
Write $G(z)=2Hz^2+(P_y*F_R)(z)$. Convolving
$F_R''\ge-4H\mathbf1_{[-T,T]}$ gives
\begin{equation}\label{convex}
 G''(z)\ge4H[1-2\arctan(T/y)/\pi]
 \ge(8\cdot.09/\pi)\arctan(.019/4.4)>.0009 .
\end{equation}
Here $T<4.4$. Within $|z|\le100$, keeping just the corresponding
support in the periodized Poisson integral gives
$\PP_{y\delta} f/L\ge(P_y*F_R)(z)+10^{-5}d_0(P_y*\phi)(z)$.
For $|z|\le.07$ the kernel on the bump is at least
$\min_{t\in\{.019,3\}}t/[\pi(.23^2+t^2)]>.105$ by unimodality.
Since $\int\phi=.04(32/35)$, this supplies the claimed decay there.
Elsewhere use half the quadratic gain from evenness and \eqref{convex},
since $.000225(.07)^2>\zeta(.04)$. Thus throughout the window
\[
 2Hz^2+\PP_{y\delta} f/L-G(0)\ge .000225z^2+\zeta d_0 .
\]
The logarithm of $p_k$ has second derivative $-4h$ at its center and third derivative $O(h/u_k)$ in the local complex window. Its cubic error is $O(L^2/(nu_k))=o(1)$. Hence at depth $y\delta$,
\[
 |p_k/W|\le C m_k n^{2Hy^2-G(0)}e^{-\zeta Ld_0}e^{-\gamma Lz^2}
\]
for some $\gamma>0$. Outside these windows the absolute binomial mass is $\cosh(2y\delta)^h$ times a binomial mass with parameter $(1+\cos(2\theta)/\cosh(2y\delta))/2$. Its folded angle changes by at most $y\delta$ by differentiation. Thus the ratio is $O(n^{-800})$ by \eqref{weight} and $.09(97)^2-2(.46)3^2>800$.

\paragraph{Keeping the degree.}
Let $M=\lfloor1/\delta\rfloor$, $r_0=D-16(M-1)$ and $r=r_0+\sum_{i=1}^{16}J_i$ for independent uniform integers $J_i$ in $[0,M-1]$. Write $T_r$ for projection onto frequencies above $r$. Put $E=W\E[T_r(p_k/W)]$. The frequencies of $W$ lie in $[-m,0]$ and $1/W$ has an absolutely convergent nonpositive-frequency expansion. Above $D$, $E$ agrees with $p_k$, and its lowest possible frequency is $r_0+1-m\ge-D$ eventually. Thus $p_k-E-\overline E$ has degree at most $D$.

Acting on the shifted ratio, the averaged projection has convolution kernel
\[
 \frac{Z^{r_0+1}}{1-Z}\left(\frac{1-Z^M}{M(1-Z)}\right)^{16},
 \qquad Z=e^{-y\delta+it}.
\]
This follows by summing geometric series. Its modulus is bounded by $Cn^{-y}\delta^{-1}(1+|t|/\delta)^{-17}$ on $[-\pi,\pi]$ since $\delta(n-r_0)=O(1)$. Transfer the spatial weight of order 12 by the triangle inequality and integrate the four Gaussian bounds, each of width $O(\delta/\sqrt L)$. The far tail is negligible since $m_k\ge1/(h+1)$. Multiply by $|W|$ on the real axis and take the even part to obtain \eqref{local}.
\end{proof}

\section{Summing the local errors}
Fix two priors $\mu,\nu$ with the same moments and set $\xi=\mu+\nu$. Integrals use $\theta=\arccos x$. For each sign separately define
\[
 M_k=m_k\int (1+r_k/\delta)^{-6}d\xi,\qquad
 A_k=\int_{\text{given sign},\,r_k\le100\delta}p_k\,d\xi .
\]
We have $A_k\lesssim M_k$. Zero $A_k$ makes both local minima zero. Otherwise set $R'_k=\max(0,\log(M_k/A_k)/L)$ and $R=R_k=\min(R'_k,R_0-.01)$. Write $z_l^\pm$ for the law of $S$ with individual mean $\pm g(u_k)$.

On the positive side linearize $x\Pr_x(S=l)/(u_k z_l^+)$ at $u_k$, writing $B_k(x)$ for the affine function. Reflect on the negative side. For $|l|\le100n$ the first two derivatives of log likelihood in the sign mean are $O(n)$ and $O(h)$ locally. Indeed for sign mean $v$ the first derivative is $(l-hv)/(1-v^2)$. On the local window $|v|=O(\delta)$, and the change in $v$ is $O_g(\delta\sqrt{\delta/u_k}+\delta^2/u_k)$. The bounds in Section 4 give slope $O_g(1/u_k+n\sqrt{\delta/u_k})$ and uniform remainder $\tau_k=O_g(L^4/(nu_k))=o(1)$, including the square of the linear log variation. Thus the two local weights of this sign have sum comparable to $u_k z_l^\pm A_k$.

For $R'_k<R_0-.01$ use Lemma \ref{two}, choosing $j=k$ unless otherwise specified. Multiply $Q$ by $B_k$ and an even trigonometric approximation to the appropriate sign indicator of degree $\lfloor n^{.99}\rfloor$. Convolution with a smooth Fourier cutoff gives a bounded factor with error $O(n^{-N})$ for any fixed $N$ on $|x|\ge n^{-.98}/2$, by rapid kernel decay. The product has degree at most $n-1$ and is even, so it is a polynomial in $\cos\theta$ with equal integrals. Only admissible $l$ of the parity of $h$ need be considered. On the selected side and in the central strip $|B_k|\lesssim_g1+r_k/\delta$ since its slope times $\delta$ tends to zero. On the opposite side outside that strip use the cutoff error. The strip is outside the supports of $f$. On the selected side, with $w_i=(1+r_i/\delta)^{-6}$, the real-axis expansion in Lemma \ref{two} gives
\[
 m_k\int_{\text{selected side}} w_k e^f\,d\xi
 \le M_k+C n^{R_k}A_k+C(m_k/m_j)n^{R_j}A_j\lesssim M_k.
\]
Indeed on the added support use $e^f\le Cn^{R_j}p_j/m_j$, elsewhere on the base support use $k$, and retain the weight outside. Here $w_j\le1.04^6w_k$. The added support lies in both local windows. When $R_k=0$ we only use $A_k\lesssim M_k$, while $n^{R_k}A_k=M_k$ for positive uncapped $R_k$. On the central strip the missing opposite-side contribution from the approximation error is controlled by $m_k\int w_k\,d\xi=M_k$, since $f=0$ there. The unapproximated $p_k$ outside the local domain is negligible. Consequently the absolute weight difference is bounded by
\[
 C_g u_k z_l^\pm\{M_k L^{-1/2}n^{-P(H,R)}e^{-\zeta Ld_0}+\tau_k A_k\}+O(n^{-10}).
\]

Choose the sign giving the minimum for the prior with smaller minimum. For a positive choice the last bound is a fraction
$\eta_k=O_g(L^{-1/2}n^{-(P-R)}e^{-\zeta Ld_0}+\tau_k)$
of the positive sum, up to the additive error, since $A_k\ge M_kn^{-R}$. This fraction tends uniformly to zero by compactness below $R_0$. The sum is bounded by twice the chosen weight plus the absolute difference. Explicitly, if $D_l$ is the absolute difference of the positive weights and $u_l$ the chosen weight, then
$(1-\eta_k)D_l\le2\eta_k u_l+O(n^{-10})$.
The difference of the minima is at most $D_l$ and $u_l$ is bounded by either sign in that prior. This argument never divides by a possibly tiny history probability. The difference of minima is thus at most
\begin{equation}\label{mins}
 C_g u_k M_k\eta_k\min(n^{-R}z_l^+,z_l^-)+O(n^{-10}).
\end{equation}
For $R'_k\ge R_0-.01$ bound the larger minimum directly with $\eta_k=1$. Reverse signs for a negative choice and sum both bounds.

Put $V=Ha_k^2/2\ge B=Hc^2/2$ and $I(V,R)=R+(4V-R)_+^2/(16V)$. The sum of the minimum in \eqref{mins} over $l$ is at most $2n^{-I(V,R)}$. For $R\le4V$ split at $Rn/(2a_k)$ and apply Hoeffding to the two tails. Otherwise use the entire positive mass. For $R\le3B$ there is an additional factor $O(L^{-1/2})$. Indeed both cutoffs are separated from their means by at least $Ha_kn/4$. At the first lattice point of each tail Stirling's bound gives $O(h^{-1/2})$ times the same exponential by the relative entropy inequality. The ratios of successive masses going outwards are at most $1-\Omega(n/h)$ by the binomial recurrence. The factor is therefore $O(\sqrt h/n)$.

The choice of $R_k$ and of the comparison center below is made separately for each sign, before summing over $l$. Thus a change of the minimizing sign with $l$ costs at most the sum of the two full bounds.

We record the margins explicitly. At the cap let $D_0=BR_0=\pi^2 c^2/64$. If $4B\le R_0$, then $I(B,R_0)\ge2\sqrt{D_0}$. Otherwise minimize $B+D_0/(2B)+D_0^2/(16B^3)$ at $B^2=3D_0/4$. Both lower bounds exceed $1.25$. Since $I$ is 1-Lipschitz in $R$, $I(V,R_0-.01)>1.24$ even without the factor involving $P-R$. Below the cap the exponent is $P-R+I(V,R)$. For $R\le4B$ it dominates $J_c$ by monotonicity in $V$. For $R<.04$ it is at least $c/2-.02$ since $P\ge1/(8H)$. For $3B\le R\le4B$ the fixed-height lower bound of Lemma \ref{var} has gained at least $B/4$ since $2B$: the convolution derivative in $R$ is $2\arctan(T/s)/\pi\ge1/2$ there. Beyond $4B$ use $P(H,R)\ge P(H,4B)$. All these margins are fixed.

Appendix \ref{bins} quantifies the following summation. Finally partition the center angles into bins of width $.04\delta$. In each bin and for each sign, among uncapped indices with $.04\le R_k<3B$, choose $j$ maximizing $R_j$ and apply Lemma \ref{two} to each such $k$. Within a bin $u_k\asymp u_j$, $m_k\lesssim1/(\sqrt h u_j)$ by Stirling, and angular spacing is at least a constant times $1/(hu_j)$ by differentiating $h\cos^2\theta$. Hence
\[
 \sum_{k\ \mathrm{in\ bin}}m_k e^{-\zeta n|\theta_k-\theta_j|}
 \lesssim (1+hu_j/n)/(\sqrt h u_j)=O(L^{-1/2}).
\]
Without the exponential the bound is $O(\sqrt L)$. At any angle the sum over bins of the supremum of $w_k$ in each bin is bounded by four convergent lattice sums. Integrating gives the same bounds for $M_k$ summed over all bins. The fixed margins absorb $O(\sqrt L)$. Since $I(V,R)\ge B>.19$ and $u_k\tau_k=O_g(L^4/n)$, the Taylor errors sum to $O_g(L^{9/2}n^{-1-.19})$. There are at most $(h+1)^2$ additive errors of size $O(n^{-10})$. The remaining sum is
\[
 O_g(n^{-s} L^{-1/2}L^{-1/2}L^{-1/2})=O_g(e^{C_0}L/n).
\]
The factors come from contour width, the sign tail and the count of effective centers. Since $t\ge c\delta$, this proves sufficiency.

\section{A single signal proving necessity on a sparse sequence}
Suppose $E_n=L-\frac52\log L-q(n)/\cstar$ tends to infinity along a subsequence. Set
\[
 b_n=\min(E_n/2,\log L),\quad \ell=e^{b_n/4},\quad
 s=1-\frac{(5/2)\log L+b_n}{L},\quad a=\cstar s .
\]
Here $a$ denotes a scale coefficient. Then $q(n)<aL$, $1\le\ell\le L^{1/4}$ and $\ell\to\infty$. Set $v=a\delta$, $w=\ell\delta$, $x_0=\eps=1/\ell$ and $\theta_0=\arccos x_0$. Use a tail on which $w_i< x_{0,i}$ and $2x_{0,i}<1$. Since $x_0$ and $v$ both tend to zero, thin the sequence recursively so that $2x_{0,i+1}<w_i/2$ and $v_i$ decreases strictly. Extend $p(z)=3z^2-2z^3$ on $[0,1]$ by constants 0 and 1 on the respective sides. Use the odd extension of
\[
 g(u)=\sum_i(v_i-v_{i+1})p(2u/w_i-1),\qquad u\ge0.
\]
The series converges uniformly by telescoping. On $[w_i,2x_{0,i}]$ every earlier term vanishes and every term from $i$ onward has reached its plateau. Their sum is $v_i$, so $t_{q(n_i)}\le w_i$. The same function is used for every retained index and is independent of the price. On each ramp $|g'|\le3v_i/w_i$ and $|ug''|\le24v_i/w_i$. On the plateaus $g'=0$ and the one-sided derivatives match at the ramp endpoints. As $v_i/w_i\to0$, the derivative away from zero tends to zero at the origin. Continuity and the mean value theorem give differentiability there. Starting the series sufficiently far out gives $|g'|\le1/2$, $|g|\le1/4$ and $g'(0)=0$. Thus $|\beta'|\le1$ and $|\cos\theta\,\beta''(\theta)|$ is bounded on smooth pieces. For \eqref{W} use the Lipschitz bound if the terminal cosine has magnitude at most $2|t|$. Otherwise its magnitude stays at least half its terminal value along the segment and one can integrate piecewise.

Take $H=H_*/s$, $R=sR_*$, $T=sX$, $y=s$, $h=\lceil Hn^2/L\rceil$ and $M=\lfloor1/\delta\rfloor$. Here $H$ is the target scale before rounding. By Lemma \ref{var}, with $P=P(H,R)$,
\begin{align*}
 \mu_0&=Ha-R/(2a)>0,\quad D_0=\mu_0^2/(2H),\quad P+D_0=s,\\
 A&=4HT,\quad \omega=4Hy,\quad
 \kappa=\mu_0/(2Ha)=2\arctan X/\pi,\quad
 \rho=2\arctan(T/(2y))/\pi<\kappa .
\end{align*}
The last four constants are independent of $s$, and $P-R$ stays bounded away from zero.

\subsection{Two priors with identical inputs}
Use $F_R(t/\delta)$ on $[-\pi,\pi]$ periodically. Define in the upper half-plane, with continuous boundary values,
\[
 \mathcal H_n(z)=\int_{-\pi}^{\pi}i\cot((z-t)/2)F_R(t/\delta)\frac{dt}{2\pi},
 \quad D_n(t)=e^{i(n+M)t-L\mathcal H_n(t)},\quad
 K_M(t)=\frac{\sin^2(Mt/2)}{M\sin^2(t/2)}.
\]
The kernel expands as $1+2\sum_{j\ge1}e^{ij(z-t)}$. The piecewise quadratic profile has absolutely summable Fourier coefficients for each $n$, so $\Re \mathcal H_n$ is nonnegative with the stated profile as boundary data.

For $\sigma=\pm1$ place unit mass at $-x_0$ and half a unit at each $\cos(\theta_0\pm T\delta)$. Add the image under $x=\cos(\theta_0+t)$ of
\[
 \eps K_M(t)(|D_n(t)|+\sigma\Re D_n(t))\,dt/(2\pi).
\]
These measures are nonnegative. The frequencies of $K_MD_n$ are at least $n+1$, so the moments through degree $n-1$ agree, including the common mass $2+O(\eps)$. Normalize to obtain $\mu_\sigma$. For calculation only, truncate the added term to $|t|\le x_0/2$. Its omitted mass is $O(\eps/(M x_0))=O(\delta)$ by the kernel bound. All remaining positive points have signal $v$ and the negative atom has signal $-v$.

\subsection{Signed mass at a magnitude count}
Work before normalization. Write $p_k(t)$ in this section for the binomial mass at angle $\theta_0+t$, $b=n(\theta_k-\theta_0)$ and $d'=b/L$. The negative weight before the sign observation is $W_k=x_0p_k(0)$. Write the positive weight as $U_k+\sigma V_k$, so
\[
 V_k=\eps\Re\int_{|t|\le x_0/2}
 \cos(\theta_0+t)p_k(t)K_M(t)D_n(t)\frac{dt}{2\pi}.
\]
Fix a sufficiently large constant $D$. Uniformly for $|d'|\le D$ and bounded complex $z$,
\[
 \log(p_k(\delta z)/m_k)=-2HL(z-d')^2+O(L^2\ell/n).
\]
This follows from the same log derivatives as in Lemma \ref{two}, using the branch real at the center. The rounding of $h$ costs $O(\delta^2)$. On the real truncated interval the second derivative is at most $-2h$, so one may further restrict to $|z|\le J$ for a sufficiently large fixed $J>D$ with arbitrarily small inverse-power error.

For bounded $b$, uniformly on each compact interval,
\begin{equation}\label{atoms}
 W_k\sim x_0m_k,\qquad U_k/W_k=n^{-R}(\cosh(Ab)+o(1)).
\end{equation}
Indeed the atoms give the displayed terms and $2Hz^2+F_R(z)\ge R$ bounds the added common part by $O(\eps n^{-R})$ relative to $W_k$. Throughout $|d'|\le D$, the atoms alone give $(U_k+\xi V_k)/W_k\ge c_1 n^{-R}e^{A|b|}$ for $|\xi|\le1$ and a fixed $c_1>0$.

Define $C(z)=(i/\pi)\int_{-T}^T F_R(t)/(z-t)\,dt$ and $\Phi(z)=-2Hz^2+iz-C(z)$. Shift the restricted integral in $z$ to height $y$, approaching the lower edge from above. Vertical sides are negligible by $\Re \mathcal H_n\ge0$ and the log expansion at $\pm J$. On the upper edge $\mathcal H_n(\delta z)=C(z)+O_J(\delta^2)$ by the cotangent expansion, and $\delta K_M(\delta z)=f(z)+O_J(\delta)$ with $f(z)=(\sin(z/2)/(z/2))^2$. After division by $x_0\eps m_k$ the integrand against $dz/(2\pi)$ is
\[
 [f(z)e^{iz}+O_J(L^2\ell/n)]\exp(L\Phi(z)+4Hb z-2Hb^2/L).
\]
By symmetry and stationarity $\Phi(iy)=-P$, $\Phi'(iy)=0$, $\Phi''(iy)=-G''(0)$ with $G$ from \eqref{convex}. Put $z=iy+r/\sqrt L$. On compact $r$ the quadratic expansion has error $O(|r|^3/\sqrt L)$ and \eqref{convex} provides Gaussian domination for bounded $b$. Consequently
\begin{equation}\label{saddle}
 \frac{V_k}{x_0\eps m_k L^{-1/2}n^{-P}}
 =C_V\cos(\omega b)+o(1),\qquad C_V=\frac{f(iy)e^{-y}}{\sqrt{2\pi G''(0)}}.
\end{equation}
This is an additive estimate, including at zeros of the cosine. Appendix \ref{audit} gives a uniform correction and an integer-count sign test. For the full window $|d'|\le D$ the absolute left side is at most $Ce^{A\rho|b|}$. Indeed for $J_y=P_y*F_R$, $|J_y'|\le A\rho$ because each sign of $F_R'$ has support of length $T$ and magnitude bounded by $A$. Hence $2H(t-d')^2+J_y(t)\ge G(t-d')-A\rho|d'|$, retaining the Gaussian width.

\subsection{Sign tail and cancellation}
Let $p_\pm(l)$ be the sign-sum mass at individual mean $\pm v$. Put
$M_k(U)=\sum_l\min(Up_+(l),W_kp_-(l))$ and
$\Delta_k=M_k(U_k+V_k)-M_k(U_k-V_k)$. Integrating the piecewise constant slope gives
\[
 \Delta_k=V_k\int_{-1}^1\Pr_+\left(S\le
 \frac{\log[W_k/(U_k+\xi V_k)]}{2\operatorname{arctanh}v}\right)d\xi .
\]
Ties affect a null set when $V_k\ne0$. Write the numerator as $RL-z'$. By \eqref{atoms} and \eqref{saddle}, $z'=\log\cosh(Ab)+o(1)$ uniformly for bounded $b$ and $|\xi|\le1$. In the full window it is at least $A|b|+\log c_1$.

For $|z'|=O(L)$ the last permissible lattice point is $j=n(R-z'/L)/(2a)+O(1+L^2/n)$, with parity that of $h$. Stirling's formula gives
\[
 p_+(j)=\frac2{\sqrt{2\pi h}}\exp\left(-D_0 L-\kappa z'-\frac{(z')^2}{8Ha^2 L}+o(1)\right).
\]
The entropy remainder is $O(h\delta^3)$ and rounding changes the exponent by $O(L/n)$. The downward ratio is $r=(h+j)(1-v)/[(h-j+2)(1+v)]$. For bounded $z'$, $1-r\sim2\mu_0 L/(Hn)$. Here is an explicit bound for the lattice correction. Put $k'=(h+j)/2$ and let $Y$ be the tail divided by the endpoint mass. For $h/4\le k'\le3h/4$ and $0<r<1$,
\[
 \frac{1-r^{\lfloor k'/2\rfloor+1}}{1-r}
 -\frac{8r^2}{h(1-r)^3}\le Y\le \frac1{1-r}.
\]
Indeed, $i$ steps below the endpoint the ratio divided by $r$ is
$(1-i/k')/(1+i/(h-k'+1))\ge1-8i/h$.
For each product of these factors, bound the deficit from one by the sum of the individual deficits. Summing the resulting quadratic correction against $r^i$ gives the lower bound. The upper bound uses monotonicity alone. For bounded $z'$ we have $h(1-r)^2\asymp L$, so $Y(1-r)=1+O(1/L)$ uniformly. Thus the probability in the integral is asymptotic to
\[
 C_S L^{-1/2}n^{-D_0}\cosh(Ab)^{-\kappa},\qquad
 C_S=\sqrt H/(\sqrt{2\pi}\mu_0).
\]
For an upper bound in the full window use $z'=A|b|+\log c_1$ by monotonicity. Now $1-r\gtrsim L/n$, and the geometric bound gives $O(L^{-1/2}n^{-D_0}e^{-\kappa A|b|})$.

For $|d'|\le D$ the mesh in $b$ is asymptotic uniformly to
$n/(2hu_k\sqrt{1-u_k^2})$, with maximum $O(L\ell/n)$. By Stirling, $m_k$ divided by this mesh is asymptotic to $\sqrt{2H/(\pi L)}$. The product bound has integrable envelope $Ce^{-A(\kappa-\rho)|b|}$. Outside this window use $|\Delta_k|\le W_k$ and the angular tail bound, increasing $D$ as necessary. Taking Riemann sums on compact intervals and then controlling the tails yields
\begin{align}
 \sum_k\Delta_k&\sim 2\sqrt{2H/\pi}\,C_V C_S I\,x_0\eps L^{-3/2}n^{-s},\label{gap}\\
 I&=\int_{\R}\frac{\cos(\omega b)}{\cosh(Ab)^\kappa}\,db
 =\frac{2^{\kappa-1}}{A\Gamma(\kappa)}
 \left|\Gamma\left(\frac{\kappa+i\omega/A}{2}\right)\right|^2>0.\nonumber
\end{align}
The substitution $t=e^{2Ab}$ gives the beta integral. The sign in \eqref{gap} therefore survives summation.

\clearpage
\subsection{Turning the gap into regret}
Write $s_n^\circ=x_0\eps L^{-3/2}n^{-s}=\delta e^{b_n/2}$ for the scale in \eqref{gap}. The truncation error $O(\delta)$ and the $O(1/n)$ variation of the full-information term in \eqref{buy} are negligible. After normalization the purchase values therefore differ by a positive constant times this scale asymptotically.

Write $B(\mu)=(1-|\E_\mu x|)/2$ for the immediate loss and $D(\mu)=A_h(\mu)-B(\mu)$ for the signed purchase disadvantage. The two inputs agree, hence so do the immediate losses. Set
\[
 D_m=\tfrac12[D(\mu_+)+D(\mu_-)],\qquad
 \Delta=A_h(\mu_+)-A_h(\mu_-)\asymp s_n^\circ .
\]
Since $\E_{\mu_\sigma}|x|=o(1)$, $D_m=p_0+o(1)$. For $Q=(\delta_{-1}+\delta_1)/2$, one has $D(Q)=p_0-1/2+o(1)$ because $g(1)>0$ and the majority sign has exponentially small error at the endpoints. These remainders are independent of price. Uniformly on the fixed price interval, $D_m>0>D(Q)$ eventually. Take
\[
 \alpha=\frac{D_m}{D_m-D(Q)}=2p_0+o(1),\qquad
 \nu_\sigma=\alpha Q+(1-\alpha)\mu_\sigma .
\]
This uses the original, untruncated priors. Their moment equality is preserved. Since $Q$ has mean zero, immediate loss is exactly affine in this mixture. For purchase, revealing the component to the oracle gives a lower bound. For an upper bound use the endpoint rule if $K=h$ and the local optimal rule otherwise. Endpoints always give $K=h$. On the local component the extra loss is at most the probability of $K=h$, so
\[
 0\le D(\nu_\sigma)-[\alpha D(Q)+(1-\alpha)D(\mu_\sigma)]
 \le (1-\alpha)\E_{\mu_\sigma}|x|^{2h}.
\]
The last expectation is $O(\delta)+(2x_0)^{2h}=o(s_n^\circ)$ by the truncation bound. Thus the two disadvantages are
$\pm(1-\alpha)\Delta/2+o(s_n^\circ)$.
As $1-\alpha$ is bounded below, the signs are opposite. These signs also exhibit why the prior comparison uses purchase values rather than just the optimal values: the same initial action cannot be optimal for both priors at the common input. A policy buying with probability $p$ incurs at least $pD(\nu_+)$ on the positive side and at least $(1-p)|D(\nu_-)|$ on the other. Its worst excess is at least $(1-\alpha)\Delta/4-o(s_n^\circ)$. Along this one subsequence,
\[
 \inf_{C_-\le p_0\le C_+}R_{n-1}^{(p_0)}(g)
 \gtrsim_{C_-,C_+}\delta e^{b_n/2},\qquad t_q\le\delta e^{b_n/4}.
\]
This proves necessity in Theorem \ref{threshold}.

\section{Examples and the exact moment cutoff for a fixed batch}
The limit and the threshold answer different questions. For example, a zero interval of half-width $1/2$ at price $1/4$ leaves excess risk $1/8$ in the limit. With no such interval the limit vanishes, and the threshold controls the argument of the inverse signal width. The construction allows very sparse subsequences. It gives neither a practical onset degree nor a signal-independent risk constant. The proof of Theorem \ref{threshold} uses an interior price interval. Sections 9--12 treat arbitrary sequences, including both endpoints.

\paragraph{A smooth signal.}
Take $g(x)=x^3/8$. This signal belongs to $\mathcal G$ because $\beta$ has bounded second derivative and $|\beta'|\le3/\sqrt{63}$. For $0\le q\le n/8$ we have $t_q=(8q/n)^{1/3}$. For prices in a compact interior interval, Theorem \ref{threshold} yields
\[
 R_{n-1}^{(C_n)}(g)=O\!\left(\left[\frac{8\cstar}{n}
 \left(\log n-\frac52\log\log n\right)\right]^{1/3}\right).
\]
Changing the leading coefficient to any fixed positive value would change this width by only a constant factor. This example explains why necessity is a statement about a class of signals. The flat portions of the signal in Section 7 allow an unbounded additive deficit to be detected along a subsequence. Any bounded deficit is allowed by Theorem \ref{threshold}.

\paragraph{Order of limits.}
For each fixed batch size, the finite-policy argument of Section 2 makes the excess vanish as more moments become available. When the zero interval is nontrivial, the adversary can increase the batch size to distinguish arbitrarily close magnitudes. Taking the supremum over batch sizes before the moment limit then gives the positive value in Theorem \ref{floor} for $C<1/2$.

\paragraph{Why a price restriction matters.}
For any signal and any $d$, immediate prediction gives $R_d^{(C)}\le1/2-C$. For example, take $q(n)=1$ and $C_n=1/2-1/n$ for $n\ge3$. Every signal in $\mathcal G$ satisfies $t_1\ge1/n$, so the risk bound holds for the entire class even though the deficit diverges. Thus the interior price assumption cannot simply be deleted.

\subsection*{An exact cutoff for a fixed batch}
Write $R_{d,h}^{(C)}$ for \eqref{risk} without the supremum over $h$. Suppose $g$ is a polynomial of degree $r\ge1$ with leading coefficient $b$. Put $D=1+h(2+r)$ and $a_0=\tfrac12(3/4)^h((1-g(1/2))/2)^h$. Then
\[
 R_{d,h}^{(C)}=0\quad(d\ge D),\qquad
 R_{d,h}^{(C)}\ge
 \frac{(g(1)-2C)_+}{8}\frac{a_0}{1+a_0}\frac{D!}{D^D}
 \left(\frac{|b|}{2}\right)^h\quad(d<D).
\]
Thus when $g(1)>2C$ even one missing moment can force a strictly positive loss. The degree condition is sufficient for every price.

\begin{proof}
Let $p_{ij}(x)$ be the probability of $i$ successes in $Y$ and $j$ in $Z$. Conditional on the counts, order carries no information. Define $s_{ij}(P)=\int xp_{ij}(x)\,dP(x)$. The best immediate loss is $(1-|\E x|)/2$. The best purchase loss is
\[
 C+\tfrac12-\tfrac12\sum_{i,j}|s_{ij}(P)|,
\]
since the optimal prediction in each cell has the sign of its score. The integrands have degree at most $D$, proving sufficiency.

Suppose $g(1)>2C$. Focus on the cell $(0,h)$ with integrand
\[
 f(x)=x(1-x^2)^h((1+g(x))/2)^h.
\]
It vanishes at both endpoints and has leading coefficient $(-1)^h(b/2)^h$. On $x_i=-1+2i/D$ put mass $\binom Di/2^{D-1}$ on the even indices for $Q_0$ and on the odd indices for $Q_1$. The $D$th finite difference annihilates all lower degrees and sends $x^D$ to $D!(2/D)^D$. Thus the laws agree through $D-1$ and their integrals of $f$ differ in absolute value by $2D!D^{-D}(|b|/2)^h$.

Let $m$ be the midpoint of those integrals. On $[-1/2,1/2]$ the range of $f$ contains $[-a_0,a_0]$ by evaluation at the two ends. Here $a_0>0$ since a nonconstant monotone polynomial cannot be constant on $[1/2,1]$. Since $|m|\le1$, there is a point $v$ with $f(v)=-a_0m$. Put $B_i=(a_0Q_i+\delta_v)/(1+a_0)$. Their scores are opposite. With $E=(\delta_{-1}+\delta_1)/2$, take
\[
 \rho=(g(1)-2C)/4,\qquad P_i=(1-\rho)E+\rho B_i .
\]
These laws still match through degree $D-1$. Their cell scores are $\pm s$ up to order, with
\[
 s=\rho\,\frac{a_0}{1+a_0}\frac{D!}{D^D}(|b|/2)^h .
\]
Under either law immediate prediction costs at least $(1-\rho)/2$. Buying and following the first $Z$ costs at most $C+1/2-(1-\rho)g(1)/2$ since $xg(x)\ge0$. Thus immediate prediction loses at least $\rho$ relative to buying. On buying, any common prediction in the selected cell incurs average excess $s/2$ across the two laws, because the scores have opposite signs. As $s\le\rho$, randomizing the purchase cannot lower average excess below $s/2$. This proves the bound.
\end{proof}

\paragraph{Identical observations, opposite predictions.}
Each $p_{ij}$ has degree at most $D-1$, so the preceding pair
even gives the same distribution of the entire batch. For a concrete
case take $h=1$, $g(x)=x/2$, $C=1/8$. Write
$E_u=(\delta_{-u}+\delta_u)/2$ and set
\[
 Q_0=(E_1+3\delta_0)/4,\qquad Q_1=E_{1/2},\qquad
 P_i=E_1/2+3Q_i/7+\delta_{-1/2}/14 .
\]
Both priors have first three moments $(-1/28,5/8,-1/112)$.
Following $Z$ costs $15/32$, strictly below the immediate loss
$27/56$. Yet $s_{01}(P_0)=-9/896$ and $s_{01}(P_1)=9/896$.
Thus even knowing the exact batch law leaves average excess at
least $9/1792$ under equal weights on the priors, including for
randomized purchase. For the two-prior game this is also the exact
minimax regret. In cells $(0,0),(1,0),(1,1)$ both score signs are
$-,-,+$, respectively. Buy, follow those signs and toss a fair coin
in cell $(0,1)$. This incurs $9/1792$ under either prior above its
own optimum. A fourth moment suffices for zero regret.

\section{Reducing the price-dependent criterion}\label{allsec}
We now prove Theorem \ref{all}. First we verify the constants
in Section 1. The minimizer $k_0$ of $d$ is $2\arctan X/\pi$ from \eqref{root}, and $d(k_0)=\cstar$. Indeed
\[
 z(k)=d'(k)/d(k)=\pi X_k^2/(4U_k)-(1-2k)/(2k(1-k))
\]
has derivative at least 4 since $X_k^2/U_k$ increases. Recall that
\[
 c_f=\min_{0<b<1}\sqrt{U_{(1+b)/2}/(\pi b(1-b))}.
\]
Its unique minimizer $b$ satisfies $\pi X_{(1+b)/2}^2/(4U_{(1+b)/2})=(1-2b)/(b(1-b))$ by differentiation and monotonicity. Numerically $b\simeq .367396$, $c_f\simeq1.790627$.

\paragraph{Reduction of the criterion.}
For $C\ge1/4$ put $p=1-2C$ and $N=np$. The minimum in the second numerator is between $\tfrac12e^{-q/\cstar}$ and $e^{-q/\cstar}$, and $c_f<\cstar$. Thus \eqref{single} reduces to
\begin{equation}\label{high}
 N=O\big(q(1+q)^{3/2}e^{q/\cstar}\big).
\end{equation}
For bounded $N$ this says $N=O(q)$. For $N\to\infty$ it says
$\log N-\tfrac52\log\log N-q/\cstar$ is bounded above. To see this, first discard $q\ge\cstar\log N$, where both hold, and observe that either condition forces $q\gtrsim\log N$ on the rest.

For $C\le1/4$ let $L=\log n$, $m=L-\tfrac52\log L$,
$\widehat C=\max(C,n^{-.34})$, $T=\log(1/\widehat C)$, and
\[
 Q_p(m,T)=\min_{k_0\le k\le1/2}d(k)(m-kT),\quad
 Q_f=c_f(L-3\log L).
\]
Then \eqref{single} is equivalent to
\begin{equation}\label{low}
 \big[\max(Q_f,Q_p(m,T))-q\big]_+=O(1).
\end{equation}
Indeed the first term requires $q\ge Q_f-O(1)$. For $q\ge3L$ all bounds hold and otherwise we may now take $q\asymp L$. Taking logs of the second inequality gives
$\max_k(q/d(k)+kT)\ge m-O(1)$ when $C\ge n^{-.34}$. For smaller prices, even at the clipped price, $Q_p\le .83d(1/2)L<1.78L<Q_f$ eventually, and lowering the price only reduces the second term. This also proves the equivalence at $C=0$.

\paragraph{Proof strategy.}
We prove the two reductions on arbitrary subsequences. Throughout the extensions we use $j$ as the count index in place of the integer $k$ in Sections 4--7. In particular, $p_j,m_j,r_j,u_j$ retain their count-indexed meanings. For sufficiency, failure for one fixed signal gives a subsequence on which the ratio diverges (a positive loss over zero width counts as infinite). For necessity, an unbounded deficit supplies a subsequence on which we construct one signal. Passing to either price range, then to bounded or diverging $N$ if needed, is therefore legitimate.

\setlength{\parskip}{2pt}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\section{The upper price endpoint}
Suppose $C\ge1/4$. We prove the assertion for \eqref{high}. If some prior in a moment class benefits from buying, revealing $x$ would also justify the price. Thus $\E |x|\ge 2C$ there and $1-\E x^2\le2p$ throughout the class by the common second moment. In particular each prior gives $O(p)$ mass to $|x|\le3/4$. Otherwise an immediate rule works throughout.

\subsection{Diverging effective scale}
Use $L=\log N$ in this section, $\delta=L/n$, $H=hL/n^2$ and $q=\cstar(L-\tfrac52\log L-A)$ with fixed $A\ge0$ by monotonicity. Put $c=q/L$, $s=c/\cstar$. The degree and the scale of frequencies still use $n$. Only factors of the form $\exp(aL)$ become $N^a$. We give details of the modifications to Sections 4--7 since $L/\log n$ may tend to zero. Positive zero intervals are trivial for sufficiency.

For $h\le.09n^2/\log n$ use Section 4 unchanged. Up to $h=.09n^2/L$ fix majority sign whenever $K/h>1/16$. This restriction costs exponentially little in $h$ since the event is rare for $|x|\le1/8$ and sign errors are rare elsewhere. For each restricted rule its score $f$ in Section 4 equals $|x|$ up to exponentially small error on $|x|\ge1/2$. Take a smooth cutoff $\chi$ equal to one on $|x|\le1/2$ and zero on $|x|\ge3/4$. Approximate $(1-\chi)|x|$ and $\chi$ to arbitrary inverse powers of $n$ by Fourier truncation in the angle, using degree $\lfloor\sqrt n\rfloor$. For $\chi f$ multiply the latter polynomial by the Section 4 approximation of $f$ with degree $n-1-\lfloor\sqrt n\rfloor$. Its uniform error before multiplication is
\[
 O_g(1/n)+O(L^2\exp[-(.96^2/.9)L+O(L/\sqrt n)])=O_g(1/n)+o(1/N).
\]
The expectation of the absolute cutoff is $O(p)$, giving $O_g(1/n)$ error. For $H\ge.46$ split majority errors at $t_q$ and $1/2$ to get $t_q+O(pN^{-.46c^2/2})+O_g(e^{-c_g h})$ for some $c_g>0$.

In the intermediate range keep the peak probability $m_j$ even in the tails. For angular distance $r_j$ as in Section 4,
\[
 p_j/m_j\le e^{-hr_j^2},\qquad
 \Pr_x(r_K\ge a)\le 2e^{-ha^2}.
\]
The first inequality follows from the affinity bound of Section 4 applied to binary relative entropy. The second applies the binomial Chernoff bound at the first included point of each one-sided tail. Fix majority for $u_j>1/4$, at exponentially small cost. For remaining counts $|x|>1/2$ gives exponentially small mass, so the angular truncation costs $O(pN^{-900})$ plus exponentially small terms. The sign tail is treated the same way. Small centers contribute at most $t_q+O(pn^{-.98}N^{-.19})$ and large local signals cost $O(pN^{-4})$. Both remainders are $o(1/n)$ since $N\le n$.

For $z=r_j/\delta\ge100$, the folded angle estimate of Section 5 gives on the shifted contour
\[
 |p_j/W|\lesssim m_j\exp\{HL[2y^2-(z-y)^2]\}
 \le m_j e^{-.08Lz^2}.
\]
After multiplication by $(1+z)^{12}$ its integral is $O(m_j\delta L^{-1/2}N^{-400})$. This avoids any use of $1/m_j$ in the tail. In the real-axis restriction, on $r_j>100\delta$ one also has $p_j\lesssim m_jN^{-400}(1+r_j/\delta)^{-12}$. The frequency margin still holds because $2n^{-.01}+16/L+3/n\to0$. On the real axis the discarded unapproximated term after affine multiplication in Section 6 costs at most
$O_g(u_j z_l^\pm M_j N^{-400})+O(n^{-10})$
by the same spatial bound and the smooth sign cutoff. The first part is absorbed by the main error as $P\le R+1/(8H)<5$.
The integral of the sum of bin suprema of the spatial weights is $O(p+\delta^5)=O(p)$, using the fixed angular separation outside $|x|\le1/2$. The bin sums thus give $O(p/\sqrt L)$ with the nearby-center gain and $O(p\sqrt L)$ without. Every fixed exponent margin beats powers of $L$. The Taylor remainder is $O_g(L^{9/2}N^{-.19}/n)$ and the main error is $O_g(pN^{-s}L^{-3/2})=O_g(L/n)$.

For necessity repeat Section 7 with $E_n=L-\tfrac52\log L-q/\cstar\to\infty$, $b_n=\min(E_n/2,\log L)$, $\ell=e^{b_n/4}$, $s=1-[(5/2)\log L+b_n]/L$. Keep the carrier $n+M$. Outside $|b|\le DL$ the sum bounded by the negative atom is at most $2x_0 N^{-HD^2}$ by the two-tail estimate above (round $h$ up). Inside, cutting the real integral at $|z|=J>D$ costs at most $O(x_0\eps m_j N^{-H(J-D)^2})$ since the Fej\'er kernel has mass one. The vertical edges after division by $x_0\eps m_j$ cost $O_J(N^{-2H[(J-D)^2-y^2]})$. Choose $D$ then $J$ sufficiently large. The remaining log remainder $O_J(L^2\ell/n)$, mesh $O(L\ell/n)$ and lattice correction $O(1/L)$ still vanish. Thus \eqref{gap} gives a purchase gap comparable to $S=\ell^{-2}L^{-3/2}N^{-s}=\delta\ell^2/p$. Write $e_h$ for the endpoint Bayes error, so $D(Q)=-p/2+e_h$
in Section 7.4. Since $g(1)>0$, $h\gtrsim n^2/\log n$ and
$p\ge1/n$ eventually, $e_h=o(p)$. The local mean disadvantage
is $D_m=C+O(x_0+\delta)$ by the perfect-information bound.
Consequently the retained fraction is
\[
 1-\alpha=\frac{p/2-e_h}{1/2+O(x_0+\delta)-e_h}\sim p.
\]
The mixing error divided by $(1-\alpha)S$ is at most
$[O(\delta)+(2x_0)^{2h}]/S=o(1)$ since $\delta/S=p/\ell^2$.
The small fraction therefore cancels before the error is estimated. Hence the regret is $\gtrsim\delta\ell^2$ while $t_q\le\delta\ell$.

\subsection{Bounded effective scale}
Immediate prediction costs at most $p/2$ in regret, which suffices when $N=O(q)$ since $t_q\ge\min(1,q/n)$. Otherwise take a subsequence with $N>0$ and $q/N\to0$. Set
\[
 n'=\lceil n/\max(q,p)\rceil,\qquad q'=q n'/n.
\]
Then $n'\ge n$ eventually, $n'p\ge\min(N/q,n)\to\infty$ (use infinity for $N/q$ if $q=0$), and $q'\le1+q/n$. Thin to increasing $n'$. Diverging-$N$ necessity applies with these indices and unchanged prices. Widths agree exactly and more supplied moments only decrease minimax regret. This transfers the counterexample to the original indices.

\section{Low prices and post-observation classification}
Return to $L=\log n$ and $C\le1/4$. For sufficiency take $q=\max(Q_f,Q_p)-A$ with fixed $A\ge0$. Write $c=q/L>1.789$ eventually. Again we may assume $g(u)>0$ for $u>0$. By finite minimax it suffices to control the average excess for each finite mixture of priors at a common input. If every component prefers buying, it suffices to bound the classification loss of a common terminal rule relative to component optima. Otherwise we bound the oscillation of purchase losses as in Section 4.

\subsection{Estimates shared by both cases}
Keep the small-batch argument and move the large-batch cutoff to $.63$ since $.63(1.789)^2/2>1$. In the intermediate range $B=Hc^2/2>.14$. The Section 4 exclusions still work since $.98+.14>1$. For classification use majority on the excluded cells and restrict the remaining weights to the angular windows, losing $O_g(t_q)$ in all.

Use Lemma \ref{two} up to $H=.63$ and only for $R\le .95R_0$. Here are the adjustments. On the bump $.04-2(.63)(.16)^2>0$. Use $f''\ge-3n^2/L$, replacing $4n/L$ by $6n/L$ in the smoothing bound. The transform ratio is at most $\sqrt{.95}<.975$, so the density and height margins remain valid. The far estimate uses $.09(97)^2-2(.63)3^2>800$. All degree bounds are unchanged. On this restricted range, the choice
$b=n^{-1}\min(1,L/400)$ also gives the finite density bound of Appendix
\ref{roots} when its hypotheses hold. We retain $b=1/n$ for the
asymptotic proof since these choices eventually agree.

Use $j$ for a magnitude count. For either sign let $A_j,M_j$ be as in Section 6 and write $R=\max(0,\log(M_j/A_j)/L)$ before capping. If either local mass is zero, that side vanishes in both priors. In this zero-mass case both purchase minima are zero. For classification a strict mixture decision agrees with every component having a strict preference, while a mixture tie forces both weights to vanish for every component of positive mixture weight. Call a side capped if $R\ge.95R_0$. Otherwise, on that side the two weights differ by at most their sum times
\begin{equation}\label{relerr}
 \eta_j=C_g[L^{-1/2}n^{-(P-R)}E_j+\tau_j],\quad
 E_j=e^{-\zeta n|\theta_j-\theta_{j_*}|},\qquad \tau_j=L^4/(nu_j),
\end{equation}
plus $O(n^{-10})$. This is Section 6 with reference center $j_*$ maximizing $R$ among uncapped indices with $R\ge.04$ in the bin for this sign. Below $.04$ take $E_j=1$. For $R\le.95R_0$ the height derivative in Section 3 is at least $1-\sqrt{.95}-4(.63)(.005)$ up to height $.005$. Integrating gives $P-R>6\cdot10^{-5}$, so the error tends uniformly to zero.

Write $v=g(u_j)$, $V=Hv^2/(2\delta^2)$ and $p_\pm(l)$ for the two sign laws with means $\pm v$. For $a,d>0$ and $\lambda$ in a compact subinterval of $(0,1)$,
\begin{equation}\label{tilt}
 \sum_l\min(ap_+(l),dp_-(l))
 \lesssim L^{-1/2}a^{1-\lambda}d^\lambda n^{-4\lambda(1-\lambda)V}.
\end{equation}
The product $p_+^{1-\lambda}p_-^\lambda$ normalizes to a binomial law of peak $O(h^{-1/2})$. Its sum is
\[
[\sqrt{1-v^2}\cosh((1-2\lambda)\operatorname{arctanh}v)]^h
=\exp[-2\lambda(1-\lambda)hv^2+O(hv^4)].
\]
Dividing the minimum by the weighted geometric mean gives at most
$\exp[-\min(\lambda,1-\lambda)|\log(a/d)+2l\operatorname{arctanh}v|]$,
whose sum is $O(1/v)$.

For a capped side use $\lambda=b$ from Section \ref{allsec}. The exponent
$(1-b).95R_0+4b(1-b)B>1.04$
by the arithmetic-geometric mean and $BR_0=\pi^2c^2/64$. For purchase oscillation the difference of minima is bounded by the minimum of the two sign totals, so \eqref{tilt} suffices with the unweighted bin sum $O(\sqrt L)$.

\paragraph{Capped cells for classification.}
Here the two priors are a component and the mixture. Use the mixture's optimal local prediction. Write $u,w$ for the component's positive and negative weights in a cell and $\bar u,\bar w$ for the mixture's. Assign each component with a cap to the capped side, choosing the side opposite the mixture prediction if both are capped. For positive assignments, when the mixture predicts negative, the component excess is at most $u$. When it predicts positive the negative side is uncapped, so $w\le2\bar w+O(n^{-10})\le2\bar u+O(n^{-10})$ by \eqref{relerr}. Averaging over the assigned components with their original mixture weights therefore costs at most
$O_g(u_j\bar M_j n^{-.95R_0}p_+(l))+O(n^{-10})$,
where $\bar M_j$ uses the mixture alone. The same partial average is bounded by the total average excess, at most $\min(\bar u,\bar w)$, hence at most a constant times $u_j\bar M_j p_-(l)$. Apply \eqref{tilt} to these two bounds and reverse signs for negative assignments. This step needs the average over components. Lemma \ref{cell} in Appendix \ref{auditmix} gives the finite inequality, including ties and additive errors.

\subsection{Classification when every component buys}
For any $H>0$ and $R\ge0$,
\begin{equation}\label{double}
 2P-(1+b)R+4b(1-b)B\ge c/c_f .
\end{equation}
Fix the height $y=c/(2c_f)$ in $P$. Minimizing the first two terms at $R=2Hy^2X_{(1+b)/2}^2$ gives $2y-8Hy^2U_{(1+b)/2}/\pi$ by integration. This proves \eqref{double}. Equality holds at $H=\pi/(8yU_{(1+b)/2})$ by the height derivative.

For two uncapped sides take the larger $\eta_j$ and call that side positive, reversing the sign coordinate if necessary. Write $U_l=u+\bar u$, $W_l=w+\bar w$. Discard cells with $U_l+W_l\le n^{-8}$, whose total is negligible. On a disagreement, $|U_l-W_l|\lesssim\eta_j(U_l+W_l)$ and the component excess is $O(\eta_j\min(U_l,W_l))$, by adding the two side errors. Here $\eta_j\gtrsim L^4/n$ absorbs the additive errors. Inside the local window each sign mean has modulus at least $v/2$. The ratio $U_l/W_l$ increases by a factor of at least $\exp(4\operatorname{arctanh}(v/2))$ per lattice step, since each adjacent mass ratio for a mixture is a weighted average of individual ratios. Thus only $O_g(1+\eta_j/v)$ lattice sites can disagree.

Use $U_l\lesssim u_jM_j n^{-R}p_+(l)$ and $W_l\lesssim u_jM_jp_-(l)$. In \eqref{tilt} use the site count in place of $O(1/v)$. This gives
\[
 O_g\left(u_jM_j L^{-1/2}\eta_j(\eta_j+v)
 n^{-[(1-b)R+4b(1-b)V]}\right).
\]
Bound the product by a constant times $L^{-1}n^{-2(P-R)}E_j^2+\tau_j^2+v^2$. The last two terms suffice since $u_j\tau_j^2\le L^8n^{-1.02}$ and $v=O(\delta)$. For $R<.04$ the main exponent exceeds $1.15$ by $P\ge1/(8H)$ and $c\sqrt{2b(1-b)}-.04(1+b)>1.15$. Otherwise \eqref{double} and the bin sum with $E_j^2$ give $O_g(n^{-c/c_f}L^{-2})=O_g(L/n)$.

\subsection{Purchase oscillation when some component declines}
Let $M=\min(\E x_+,\E x_-)$, where $x_\pm=\max(\pm x,0)$. This is the improvement with complete information. Orient $S$ toward this minority side and predict it only if $S\ge .7hc\delta$. Outside $|x|\le t_q$, the majority-to-minority error probability is at most $n^{-1.7^2 B}$ and the reverse probability is at most $n^{-.3^2 B}$. For a component preferring immediate prediction,
\[
 M\le C+t_q+n^{-.4}+Mn^{-.012}.
\]
The mean fixes the minority side and the oscillation of $\E|x|$ is $O(1/n)$. Hence $M=O(\widehat C+t_q)$ throughout the class.

Take $m'=m-A'$ with fixed $A'$ large enough that $q\ge Q_p(m',T)$. Let $k$ be its minimizer and $y=(m'-kT)/L\ge.829$ eventually. The equation $z(k)=T/(m'-kT)$ has a unique solution since $z'\ge4$, the right derivative is less than one and $z(1/2)>.34/.829$. For $T=0$ take $k=k_0$. At fixed height $y$ minimizing over $R$ gives
\begin{equation}\label{singleheight}
 P-kR+4k(1-k)B\ge y
\end{equation}
since $c\ge yd(k)$ and the first two terms at the fixed-height minimum give $y-4Hy^2U_k/\pi$. There is a uniform strict margin below $R=.04$ since the minimizing $R=2Hy^2 X_k^2$ exceeds $.077$.

For this argument refine $M_j$ separately for each sign by restricting its integral to that sign together with $|x|\le n^{-.98}/2$. Section 6 still applies: the central strip is included on both sides, the opposite exterior has arbitrary inverse-power cutoff error, and the domain for comparing centers is fixed for each sign. Capped terms may use the larger unrestricted mass. For the sign realizing the smaller minimum, say positive, the absorption argument of Section 6 now gives, up to the additive errors,
\[
 O_g\left(u_j\eta_j\min(M_j^+n^{-R}p_+(l),M_j^-p_-(l))\right).
\]
The Taylor term sums to $O_g(L^{9/2}n^{-1-.14})$ using the unrestricted mass and $I\ge B$. For the other term use \eqref{tilt} with $\lambda=k$ and \eqref{singleheight}. With the same $E_j$ on both signs the bin estimate gives
\[
 \sum_j E_j u_j M_j^\pm\lesssim L^{-1/2}\left(\int x_\pm\,d\xi+\delta\right)
\]
for $R\ge.04$. Indeed $u_j\le|x|+r_j$ and on the opposite central strip $u_j\le2r_j$. The factor $r_j$ costs $\delta$ and one power of spatial decay. Below $.04$ replace $L^{-1/2}$ by $\sqrt L$, absorbed by the strict margin. H\"older's inequality and $k\le1/2$ yield total main error $O_g(L^{-3/2}n^{-y}(\widehat C+t_q)^k)$. If $t_q\le\widehat C$ use $n^{-y}\widehat C^k=e^{-m'}$; otherwise $t_q\ge n^{-.34}$. Both give $O_g(t_q)$.

\section{Matching low-price obstructions}
Pass to a subsequence where the larger of the two thresholds in \eqref{low} exceeds $q$ by an amount tending to infinity, retaining one branch. We reuse Section 7 with the following parameter changes. In both cases write $cL>q$, $v=c\delta$, $w=\ell\delta$, $x_0=\eps=1/\ell$. The same thinning and ramp construction gives one signal with $t_q\le w$. In the formulas of Section 7 the atom displacement parameter is now $T_a=yX'$; $T$ continues to denote the price logarithm. Use $R=2Hy^2(X')^2$, $h=\lceil Hn^2/L\rceil$.

The estimates \eqref{atoms} and \eqref{saddle} for unit negative mass apply with $A=4HyX'$ and $\omega=4Hy$. Indeed the stationarity condition is $8Hy(X'+\arctan(1/X'))=\pi$ in both constructions, the compact-window log error is $O_J(L^2\ell/n)$, and the curvature in \eqref{convex} is bounded below. The parameters stay in compact positive ranges with $P-R$ bounded away from zero. The carrier and the moment cancellation do not change.

\subsection{Classification obstruction}
Put $a_n=\min((Q_f-q)/(2c_f),\log L)$, $\ell=e^{a_n/5}$,
$c=c_f[1-(3\log L+a_n)/L]$. Use the equality case of \eqref{double} with $X'=X_{(1+b)/2}$. Here $b$ denotes the fixed minimizer defining $c_f$; denote the moving coordinate $n(\theta_j-\theta_0)$ by $r$. Stationarity in $b$ gives
\[
 R=(4-8b)B,\qquad D=(Hc-R/(2c))^2/(2H)=4b^2 B,\qquad
 2P-R+D=c/c_f .
\]
At $c=c_f$, $.13<2(P-R)<.15$ by substitution; the exponents scale with $c/c_f$.

Take the two opposite perturbations of Section 7.1 with equal mixing weights. Before normalization, after truncating the perturbation as in Section 7, write the two positive weights at count $j$ as $U_j\pm V_j$, and the negative weight as $W_j$. Restrict to $|r|\le1/4$. The cosine in \eqref{saddle} is uniformly positive there. Thus
\[
 U_j\asymp x_0m_j n^{-R},\qquad
 r_j^*=|V_j|/U_j\asymp\eps L^{-1/2}n^{-(P-R)},\qquad r_j^*/v\to\infty .
\]
For $a=U_jp_+(l)$, $d=|V_j|p_+(l)$ and $e=W_jp_-(l)$ the excess of the mixture optimum over the mean of the separate optima in this cell is
\[
 \min(a,e)-[\min(a+d,e)+\min(a-d,e)]/2=(d-|a-e|)_+/2.
\]
This is at least $d/4$ for $|\log(a/e)|\le r_j^*/4$. The band has at least a constant times $r_j^*/v$ permissible sites centered at $Rn/(2c)+O(n/L)$. Throughout it Stirling's formula gives $p_+(l)\asymp h^{-1/2}n^{-D}$ since the quadratic exponent is $DL+O(1)$ and $h\delta^3=o(1)$. The resulting contribution at $j$ is at least a constant times
$U_j(r_j^*)^2 n^{-D}/(v\sqrt h)$. The sum of $m_j$ on this window is comparable to $L^{-1/2}$ by the mesh calculation in Section 7.3. Every other contribution is nonnegative. The lower bound is therefore of order at least
\[
 x_0\eps^2 L^{-2}n^{-c/c_f}=\delta\ell^2.
\]
Restoring the original pair costs $O(\delta)$ in total and normalization divides by a bounded common mass.

For any $C\le1/4$ mix each original prior with the symmetric endpoint law in proportion $1:3$. The immediate loss tends to $1/2$ and buying with majority sign costs at most $3/8+o(1)$ under both priors and their mixture. The endpoints never enter the selected window, so at least one quarter of the original window bound survives. This proves failure since $t_q\le\delta\ell$.

\subsection{Purchase obstruction}
If $Q_p\ge Q_f$, the clipping is inactive eventually. Set
\[
 a_n=\min((Q_p-q)/4,\log L),\qquad
 \ell=e^{a_n/4},\quad m'=m-a_n,\quad c=Q_p(m',T)/L .
\]
Here $Q_p$ without arguments denotes $Q_p(m,T)$. Since $d(k)<2.14$ on the interval, $cL>q$ and eventually $c>1.789$. Use its minimizer $k$, $y=(m'-kT)/L$, $X'=X_k$ and $H=\pi/(8yU_k)$. The optimality equation for $k$ and equality in \eqref{singleheight} give
\[
 R-T/L=(2-4k)Hc^2,\quad \mu_0=Hc-(R-T/L)/(2c)=2kHc,\quad
 P+\mu_0^2/(2H)=m'/L .
\]
Here $R/R_0=X_k^2/U_k^2<.36$. Pass to convergent parameters. Change only the negative atom's mass to $C/4$. The priors still match moments and have common mass $1+C/4+O(\eps)$. With $W_j$ still denoting the unit-atom weight, the log ratio in Section 7.3 becomes
\[
 \log\frac{CW_j/4}{U_j+\xi V_j}
 =(R-T/L)L-\log(4\cosh(Ar))+o(1)
\]
on bounded $r$, uniformly for $|\xi|\le1$. Thus the sign-tail calculation uses $R-T/L$ in place of $R$ and yields the factor
$C_S L^{-1/2}n^{-\mu_0^2/(2H)}(4\cosh(Ar))^{-k}(1+o(1))$.
For the full window the atom bound gives
$z'\ge A|r|+\log(4c_1)$ after the shift $R\mapsto R-T/L$.
The geometric tail bound in Section 7.3 still applies since
$\mu_0=2kHc$ is bounded away from zero. Multiplication by the
saddle bound gives the integrable envelope
$O(\exp[-A(k-2\arctan(X_k/2)/\pi)|r|])$ uniformly by compactness. The beta integral in \eqref{gap} remains strictly positive at the limit. The normalized purchase gap is comparable to $\ell^{-2}L^{-3/2}e^{-m'}=\delta\ell^2$.

The value of information before cost is bounded by the negative first moment, at most $Cx_0/4+O(\delta)=o(C)$ since $C\ge n^{-.34}$. The endpoint mixture in Section 7.4 thus retains a fraction bounded below of each original prior. Its error is $O(\delta)+(2/\ell)^{2h}=o(\delta\ell^2)$. The two purchase decisions differ and force regret $\gtrsim\delta\ell^2$. This completes the proof of Theorem \ref{all}.

\paragraph{Where the two bounds meet.}
For $C=n^{-\beta}L^{-\gamma}$, $0<\beta<.34$, let $k_\beta$ minimize $d(k)(1-k\beta)$ and let $A(\beta)$ be that minimum. The derivative bound on $z$ gives a shift $O(\log L/L)$ in the optimizer. Hence
\[
 Q_p=A(\beta)L-d(k_\beta)(5/2+k_\beta\gamma)\log L+o(1).
\]
As $A'=-k_\beta d(k_\beta)<0$, it meets $c_f$ once, at $\beta_\times\simeq .31996046$. At equality the log corrections meet at $\gamma_\times=1/(2k_{\beta_\times})-3\beta_\times\simeq .059575$. Below the crossing the purchase obstruction dominates, and above it the classification obstruction dominates.

\clearpage
\normalsize
\setlength{\parskip}{3pt}
\appendix
\section{Uniform saddle expansion and a sign test}\label{audit}
We make precise which features of \eqref{saddle} are uniform when the price changes.
In particular the leading cosine can give the wrong sign at an actual integer count.
The proof of Theorem \ref{all} uses the additive version of the estimate.

\paragraph{Parameters.}
In this appendix write $r=n(\theta_j-\theta_0)$ for the moving coordinate
and $T$ for the scaled atom displacement (not the price logarithm).
Take $L\to\infty$ with $L\le\log n$, $\delta=L/n$, $x_0=\eps=1/\ell$,
where $\ell\to\infty$ and $\ell\le L^{1/4}$. Let $H,T,y$ range over a
compact subset of $(0,\infty)^3$ satisfying
\[
 R=2HT^2,\qquad 8H[T+y\arctan(y/T)]=\pi .
\]
Thus $P=P(H,R)$ is attained at $y$. Use $h=\lceil Hn^2/L\rceil$ and
$M=\lfloor 1/\delta\rfloor$. The assertion concerns the truncated signed integral
$V_j$ of Section 7.2, before normalization. The negative atom does not enter it.

Set $z_0=iy$, $\omega=4Hy$ and use $\Phi$ and $f$ from Section 7.2. Define
\[
 g_2=-\Phi''(z_0),\quad \phi_i=\Phi^{(i)}(z_0),\qquad
 a_r(z)=f(z)e^{iz}\exp(4Hr(z-z_0)).
\]
Here $g_2=G''(0)$ is real and bounded away from zero by \eqref{convex}.
Write $a,a',a''$ for $a_r$ and its first two derivatives at $z_0$.
In particular $a=(\sinh(y/2)/(y/2))^2e^{-y}>0$.

\begin{lemma}\label{firstorder}
Uniformly for $|r|\le B$ with $B$ fixed, the normalized integral satisfies
\begin{align}
 \mathcal V_j
 &=\frac{V_j}{x_0\eps m_j L^{-1/2}e^{-LP}}
 =\frac{\Re\{e^{i\omega r}(a+J_r/L)\}}{\sqrt{2\pi g_2}}
     +O_B(L^{-2}),\label{expansion}\\
 J_r&=\frac{a''}{2g_2}+\frac{\phi_3 a'}{2g_2^2}
 +\frac{\phi_4 a}{8g_2^2}+\frac{5\phi_3^2a}{24g_2^3}-2Hr^2a .
 \nonumber
\end{align}
Constants may depend on the compact parameter set.
\end{lemma}

\begin{proof}
Choose the horizontal cutoff $J$ of Section 7.2 large enough, uniformly
over the compact set. On the real axis the omitted part divided by
$x_0\eps m_j$ is at most $2\exp(-HL(J-|r|/L)^2)$ by the likelihood
ratio bound and the unit mass of the kernel. On the vertical edges the
same normalization gives
$O_J(\exp[-2HL((J-|r|/L)^2-y^2)])$ by the log expansion, since
$\Re\mathcal H_n\ge0$. Both costs are exponentially small even after
multiplication by $\sqrt L e^{LP}$. On the horizontal contour the error in the
amplitude is $O_{B,J}(L^2\ell/n)$ as in Section 7.2, including the floors
and ceilings. By \eqref{convex} the normalized integration of this error
costs only a constant factor. In particular it is $o(L^{-2})$ even for
$L=\log(n(1-2C))$ when this tends to infinity.

Set $z=z_0+u/\sqrt L$ and $t=L^{-1/2}$. After factoring out $e^{i\omega r}$
and the Gaussian $\exp(-g_2u^2/2)$, the integrand to expand is
\[
 a_r(z_0+tu)e^{-2Hr^2t^2}
 \exp\!\left(\phi_3u^3t/6+\phi_4u^4t^2/24+
             \phi_5u^5t^3/120+O(t^4|u|^6)\right).
\]
For $|u|\le L^{1/12}$ the exponent here is uniformly bounded. Taylor expansion
to degree three in $t$ has remainder $O_B(t^4(1+|u|^{12}))$:
the phase derivatives through order six and amplitude derivatives through
order four are bounded on a common neighborhood of the saddles.
Outside this symmetric window the original shifted integrand after normalization
is bounded by $C_B e^{-c u^2}$ by \eqref{convex}, and Gaussian polynomial
tails satisfy the same type of bound. Odd terms integrate to zero.
Using Gaussian moments $1/g_2,3/g_2^2,15/g_2^3$ gives \eqref{expansion}.
\end{proof}

\paragraph{Failure of a relative sign rule.}
At fixed $H,T$ let $g_2'$ denote the derivative in the height coordinate of
$-\Phi''(iy)$, evaluated at the saddle. Direct differentiation gives
\[
 g_2=4H\left(1-\frac2\pi\arctan(T/y)\right)
    +\frac{8HTy}{\pi(T^2+y^2)},\qquad
 g_2'=\frac{16HT^3}{\pi(T^2+y^2)^2}>0 .
\]
Thus $\phi_3=i g_2'$, $\phi_4$ is real, and
$a'/a=4Hr+iB_y$ where $B_y=1+2/y-\coth(y/2)>0$ by $e^y>1+y$.
The second derivative of $f(z)e^{iz}$ at $iy$ is real. Consequently
\[
 \Im J_r=4Hra\left(\frac{B_y}{g_2}+\frac{g_2'}{2g_2^2}\right).
\]
Let $r_0=\pi/(2\omega)$ and
$\sigma=(4Hr_0/\omega)(B_y/g_2+g_2'/(2g_2^2))>0$.
For fixed $\lambda$, choose the attainable $r$ nearest to
$r_0-\lambda\sigma/L$. Its distance from the target is
$O(L\ell/n)=o(L^{-2})$ by the mesh calculation in Section 7.3.
Then
\[
 \mathcal V_j=\frac{a\omega\sigma}{\sqrt{2\pi g_2}}\,
              \frac{\lambda-1}{L}+O(L^{-2}).
\]
At $\lambda=1/2$ the leading cosine is positive but the signed integral is
negative for all sufficiently large indices. At $\lambda=2$ both are positive.
This is a statement about a local signed contribution, not the sign of total
regret. In Section 12.1 the window $|r|\le1/4$ stays separated from this
zero. For the signed sum in Sections 7.3 and 12.2, first use
\eqref{expansion} on fixed compact intervals, then the original integrable
envelope outside. No uniform relative error at zeros is needed.

\clearpage
\section{Root placement and the frequency budget}\label{roots}
This appendix gives finite estimates for the construction in Section 5.
Positivity of the density and availability of the required degree are
separate conditions. We write $\beta$ for the radial smoothing distance
called $b$ in that section. It is unrelated to the signal angle.

\subsection{A bound for centroid discretization}
Suppose $\sigma\ge s_0>0$ relative to $dt/(2\pi)$ and the total mass is
an integer $m$. Partition the circle, cut at a fixed origin, into arcs
of unit mass. Use the centroid on the lifted interval of each arc.
Let $f$ be Lipschitz and
$\sigma=m-2\Lambda(3\PP_\beta-2\PP_{2\beta})f$.
For the product $W$ of Section 5 with distance $\beta$ and any $v\ge0$,
\begin{equation}\label{centroid}
 \left|\log|W(\theta-iv)|-\PP_v f(\theta)\right|
 \le \frac{\pi}{s_0\sinh(v+\beta)}
      +\frac{12\beta}{\pi}\log(3/2)\operatorname{Lip}(f).
\end{equation}
No upper bound on the density is needed.

\begin{proof}
For a unit-mass interval $[a,b]$, write $Y$ for a point with that law,
$\gamma=\E Y$, and $l=b-a$. Taylor's integral formula gives
\[
 \E K(Y)-K(\gamma)
 =\int_a^b K''(u)\{\E(Y-u)_+-(\gamma-u)_+\}\,du .
\]
The bracket is nonnegative by convexity. The chord of $(x-u)_+$ gives
an upper bound $(\gamma-a)(b-u)/l-(\gamma-u)_+$, maximized at
$\gamma=u$, hence at most $l/4$. This controls the sum of absolute
cell errors by $(\max l)\|K''\|_{L^1(dt)}/4$.
Here $\max l\le2\pi/s_0$. For the kernel
$K(t)=\log|1-e^{-s+it}|$, $s=v+\beta$, differentiation gives
\[
 K'(t)=\frac{\sin t}{2(\cosh s-\cos t)},\quad
 K''(t)=\frac{\cosh s\cos t-1}{2(\cosh s-\cos t)^2}.
\]
The extrema of $K'$ are $\pm1/(2\sinh s)$, so its total variation
is $2/\sinh s$. This proves the first term. The continuous logarithmic
potential including the mean is $\PP_v(3\PP_{2\beta}-2\PP_{3\beta})f$
by Fourier multiplication. The real-line smoothing kernel is
\[
 \frac{6\beta}{\pi}\left(\frac1{x^2+4\beta^2}
                    -\frac1{x^2+9\beta^2}\right).
\]
It is positive with mass one and absolute first moment
$12\beta\log(3/2)/\pi$. Periodization and the contraction of $\PP_v$
give the other term.
\end{proof}

\subsection{Why positivity needs its own check}
For the four separated profiles in Section 5 the contribution of a single
profile to $\Lambda f$ on its support is bounded above by its real-line
value. Indeed, the other periodic copies are nonnegative and vanish
at the evaluation point, so each contributes nonpositively in the
difference formula. The same applies to the other three profiles.
Off the supports the base contribution is nonpositive.
The added bumps contribute at most $.00008n$ by the split in Section 5.
Thus when $R\le.95R_0$ and $.09\le H\le.63$,
\[
 \Lambda f\le(.975+.00008)n,\qquad f''\ge-3n^2/L .
\]
For $m=\lfloor1.9995n\rfloor$ the smoothing identity therefore implies
\[
 \frac{\inf\sigma}{n}\ \ge\
 1.9995-\frac1n-2\left(.975+.00008+\frac{6n\beta}{L}\right).
\]
With $n\ge512$ and $\beta=n^{-1}\min(1,L/400)$ the right side exceeds
$.017$. This assumes the stated profile separation and bounds, including
the bump hypothesis where applicable. For $L\ge400$ the distance is
unchanged, so the asymptotic lemma and its applications are unchanged.
Smaller distances can increase the first term of \eqref{centroid}.

\paragraph{A finite example with a negative density.}
Take $n=512$, $L=\log n$, $h=19200$, $H=hL/n^2$, $k=j=768$,
$R=.95R_0$, and no bump. Put $T=\pi\sqrt{.95}/(8H)$.
At a center the real-line contribution to $\Lambda g_\beta/n$
from that profile alone, with $\beta=1/n$ and $u=1/L$, is
\[
 \frac{8H}{\pi}\left[T-3u\arctan(T/u)+4u\arctan(T/(2u))\right].
\]
This follows by differentiating the Poisson integral of the parabola
at heights $u$ and $2u$ and combining the results with weights $3,-2$.
It lies between $1.1007$ and $1.1008$. For example,
use $\arctan(T/u)=\pi/2-\arctan(u/T)$ and the analogous identity at
$2u$. Fourteen terms of the alternating series with next-term bounds
suffice, using $3.1415926<\pi<3.1415927$ and the first sixteen terms
of $L=18\sum_{j\ge0}3^{-2j-1}/(2j+1)$ with a geometric remainder.

On the lifted line the successive centers have gaps at least
$2\arcsin(1/5)>.4$ and $T\delta<.011$. The $i$th other support
on either side is therefore at distance at least $.38i$.
Since $|\partial_s P_s(x)|\le1/(\pi x^2)$, the total absolute
contribution of all these supports after division by $n$ is bounded by
\[
 \frac{5\delta^2}{\pi}\,\frac{8HT^3}{3}\,\frac{4}{.38^2}<.005 .
\]
Here $8HT^3/3$ is the integral of the profile and
$2\sum_{i\ge1}i^{-2}<4$. Consequently $\sigma/n<-.19$
at the center. This example tests the density alone. Section 5 requires
sufficiently large indices and does not assert finite feasibility at 512.

\subsection{An exact support test}
Use $D,M,r_0$ of Section 5 and assume $M\ge1$ and $r_0\ge0$.
The support argument requires
\begin{equation}\label{budget}
 m\le D+r_0+1=2D+1-16(M-1).
\end{equation}
In fact write $p/W=\sum a_l e^{il\theta}$, a series bounded above in
frequency. The coefficient multiplier of the averaged projection is
$\Pr(r<l)$, zero for $l\le r_0$ and one for $l>D$. Multiplication by
$W$ shifts frequencies only downwards by at most $m$. Thus $E$ agrees
with $p$ above $D$ and has no frequency below $-D$ under \eqref{budget}.
Conjugation handles the other end for real $p$. For the usual choices
$D=n-2-\lfloor n^{.99}\rfloor$, $M=\lfloor n/L\rfloor$, it suffices that
$2n^{-.01}+16/L+3/n\le.0005$, eventually true in both scales.
For example $n=512$, $L=\log n$ gives $r_0<0$, irrespective of the
choice of smoothing distance.

The one-frequency boundary is sharp for this support argument. Take
$r_0$ odd and $m=D+r_0+2$. Let $W=1-\rho^m e^{-im\theta}$
with $0<\rho<1$, obtained from equally spaced roots with an appropriate
choice of origin. Set $h=(r_0+1)/2$ and $p=\cos^{2h}\theta$.
The top coefficient of $p/W$ is $4^{-h}$ at $r_0+1$.
Only the event that all sixteen auxiliary integers vanish retains it,
with probability $M^{-16}$. Hence the coefficient of
$p-E-\overline E$ at $-D-1$ is $\rho^m4^{-h}M^{-16}>0$, and the
even part retains it. This shows failure for this construction with
one extra root, without claiming a lower bound for other approximants.

\clearpage
\section{Local mass transfer and angular summation}\label{bins}
Let $L\to\infty$, $L\le\log n$, $\delta=L/n$ and $.09\le H=hL/n^2\le.63$.
Fold the angle to $\vartheta=\arccos|x|$, so $r_k=|\vartheta-\theta_k|$.
Write $W_{k,s}=(1+r_k/\delta)^{-s}$ and $w=.04$.
All bounds below allow arbitrary subsets of the geometric range
$n^{-.98}\le u_k=\sqrt{k/h}\le1/4$.

\paragraph{Changing the reference center.}
Use any common finite positive measure $\xi$ for the indices in a bin,
and $M_k=m_k\int W_{k,6}\,d\xi$. For $A_k$ as in Section 6, the
entropy bound of Section 10 and $6\log(1+t)-HLt^2\le9/(HL)$ give
$A_k\le e^{9/(HL)}M_k$. Thus for $A_k>0$ and
$0\le R_k\le\max(0,\log(M_k/A_k)/L)$,
\[
 e^{LR_k}A_k\le e^{9/(HL)}M_k,\qquad
 (m_k/m_j)e^{LR_j}A_j\le (1+w)^6e^{9/(HL)}M_k
\]
when $j$ satisfies the same hypotheses in the bin. The second bound
uses $W_{j,6}\le(1+w)^6W_{k,6}$ pointwise, cancelling the peak ratio.
This also works with the measure restricted to the chosen side plus
the central strip. It requires no independence of the choice of $j$.

\paragraph{A finite bound.}
Use bins of width $w\delta$, clipped at the endpoints. For a nonempty
subset $I$ in one bin and reference $j$ there, let $u_-,u_+$ be the
extremes on $I\cup\{j\}$. For $\alpha>0$ put
$E_k=\exp(-\alpha n|\theta_k-\theta_j|)$. Then
\begin{align*}
 \sum_{k\in I}m_k E_k
 &\le\frac{\min\{1+2hu_+w\delta,\ \coth(\alpha n/(4hu_+))\}}
 {\sqrt h\,u_-}\\
 &\le\frac{1+\min\{2hu_+w\delta,4hu_+/(\alpha n)\}}{\sqrt h\,u_-}.
\end{align*}
Indeed Stirling bounds give
$m_k\le e^{1/(12h)}/\sqrt{2\pi h u_k^2(1-u_k^2)}\le1/(\sqrt h\,u_-)$.
Consecutive angles are separated by at least $1/(2hu_+)$ by differentiating
$h\cos^2\theta$. Count the points or sum two geometric tails from $j$
with the center counted once. Use $e^t-1\ge t$ for the last inequality.
For $\alpha=0$ retain only the count bound. The additive one accommodates a singleton.

Eventually $nu_-\ge n^{.02}\ge L$, giving $u_+/u_-\le1+w$ by the
Lipschitz bound for cosine. A common upper bound is then
\[
 S_\alpha=\frac{H^{-1/2}+(1+w)\sqrt H\min\{2wL,4/\alpha\}}{\sqrt L},
\]
with $4/0=+\infty$. The two terms inside the minimum agree at
$L=2/(w\alpha)$. This is a crossover of bounds only.

\paragraph{Summing across bins.}
At fixed $\vartheta$, the sum of the bin suprema of $W_{k,s}$ is at most
$1+2\sum_{i\ge0}(1+iw)^{-s}\le3+2/[w(s-1)]$ for $s>1$,
by counting outwards on either side. Thus with one reference per bin
$\sum_k E_k M_k\le13 S_\alpha\int d\xi$.
For $\xi$ restricted to the chosen side and $|x|\le n^{-.98}/2$
on the opposite side, write $x_\pm=\max(\pm x,0)$ for the selected sign.
Then $u_k\le x_\pm+2r_k$ since in the opposite strip $|x|\le u_k/2$.
Consequently
\[
 \sum_k u_k E_k M_k
 \le S_\alpha\left(13\int x_\pm\,d\xi+31\delta\int d\xi\right).
\]
For Section 10, on $|x|>1/2$ one has $r_k\ge1/4$, so the factor
13 in the first bound there may be replaced by
$(1+\pi/(2w\delta))(4\delta)^6$ using a grid starting at zero.
This is $o(p)$ since $np\to\infty$. The remaining mass is $O(p)$
in the purchase case of that section.
For fixed $\alpha=\zeta$ or $2\zeta$ the summation thus supplies
$L^{-1/2}$, whereas the count alone costs $L^{1/2}$.
In Section 6 the two other factors $L^{-1/2}$ come from the
contour integral and the sign tail, giving $L^{-3/2}$ in total.

\paragraph{Sharpness for the geometry alone.}
Fix $0<u_*<1/4$, take $h$ nearest to $H_*n^2/L$ for fixed
$.09<H_*<.63$, and $j$ nearest to $hu_*^2$. Include every index
in a bin of width $w\delta$ centered at $\theta_j$. Uniformly for
$0\le\alpha\le A$ with fixed $A>0$,
\[
 \sum_{k\in I}m_k E_k
 \sim \sqrt{\frac{2H_*}{\pi L}}
 \begin{cases}
 2(1-e^{-\alpha wL/2})/\alpha,&\alpha>0,\\
 wL,&\alpha=0 .
 \end{cases}
\]
Indeed the absolute mesh in $b=n(\theta-\theta_j)$ is uniformly
asymptotic to $n/(2hu_*\sqrt{1-u_*^2})=o(1)$. By Stirling the peak
divided by the mesh is uniformly asymptotic to the displayed prefactor.
The quadrature error for $e^{-\alpha|b|}$ before multiplication by
that prefactor is bounded by four times the maximal mesh, including
endpoints, since total variation is at most two. The integral stays
bounded away from zero. This proves both orders for unrestricted
geometric bins. It makes no assertion about how many centers survive
the signal condition in \eqref{range} or about a minimax lower bound.

\clearpage
\section{Growth for width parameters bounded away from zero}\label{rescale}
Use $p=1-2C$, $N=np$ and the notation of Theorem \ref{positiveall}.
For $q>0$ set
\[
 D(q,C)=\max\left\{
 (1+q)^{-2}e^{-q/c_f},\
 (1+q)^{-3/2}\min_{k_0\le k\le1/2} C^k e^{-q/d(k)}
 \right\},\quad \Psi_n=ND(q,C)/q .
\]
The scale used below separates the moment degree from the
exponential estimates.

\begin{theorem}\label{outside}
For arbitrary $q_n>0$ and $0\le C_n\le1/2$ each fixed
$g\in\mathcal G$ satisfies $W_n(g)=O_g(1+\Psi_n)$.
On any infinite index set where $\Psi_n\to\infty$ and
$\liminf q_n>0$, $W_n(g)/\Psi_n\to0$ for each fixed signal.
Given any countable list $B_n^{(j)}\to\infty$ of positive sequences
on this set, some fixed admissible signal positive on $(0,1]$
and some subsequence satisfy
$B_n^{(j)}W_n(g)/\Psi_n\to\infty$ for every fixed $j$ and
$\log(1+W_n(g))/\log\Psi_n\to1$.
One signal suffices for countably many such problems with a separate
subsequence for each.
\end{theorem}

\begin{proof}
First restrict to an infinite index set with $\Psi_n\to\infty$
and $q\to\infty$. Define
\[
 L=\log(q/D(q,C)),\qquad M_0=e^L=N/\Psi_n,\qquad
 \delta=L/n,\qquad F=pLe^{-L}=\frac{L}{n}\Psi_n .
\]
Thus $M_0\le N\le n$ eventually, $L\to\infty$, and
\[
 q/\cstar+\tfrac52\log q+O(1)\le L
 \le q/c_f+3\log q+O(1).
\]
Indeed the classification term gives the upper bound on $L$,
and evaluating the minimum at $k_0$ bounds $D$ from above.
In particular $c=q/L$ is eventually between $1.789$ and $2.14$.
We will prove
\begin{equation}\label{scaledbound}
 R_{n-1}^{(C)}(g)\lesssim_g t_q+F.
\end{equation}
All angular widths, frequencies, $h=Hn^2/L$ and moment constraints
still use the actual $n$. Only exponents from likelihoods and
contour shifts use $M_0$. In particular $1/n=o(F)$ and
$\delta/F=1/\Psi_n$.

\paragraph{Recentring.}
At high prices $C\ge1/4$, comparing $D$ with
$q^{-3/2}e^{-q/\cstar}$ gives
$q=\cstar(L-\tfrac52\log L)+O(1)$.
At lower prices define $m,Q_f,T,Q_p$ by Section \ref{allsec}
with this $L$ and with $\widehat C=\max(C,e^{-.34L})$.
The classification term gives $Q_f-q\le O(1)$.
Using the actual price, the logarithm of the ratio of the purchase term to
$q e^{-L}$ equals
$m-\max_k(q/d(k)+k\log(1/C))+O(1)$ for $C>0$.
Below the cutoff, even the clipped term divided by $q e^{-L}$
is exponentially small by $.83d(1/2)<c_f$, using $k=1/2$.
Thus the maximum of
$(Q_f-q)/c_f$ and $m-\max_k(q/d(k)+kT)$ is bounded in absolute
value, since $D=q e^{-L}$ and $q\asymp L$.
Indeed $Q_p$ is the zero of $m-\max_k(q/d(k)+kT)$ as a
function of $q$. Every affine slope in the maximum has magnitude
between $1/d(1/2)$ and $1/\cstar$. These bounds give $q=\max(Q_f,Q_p)+O(1)$.
If the purchase term realizes $D$, clipping is inactive and
$Q_p-q=O(1)$. If the classification term realizes $D$, then
$Q_f-q=O(1)$.

\paragraph{Upper bound with two scales.}
A positive zero interval is immediate. Otherwise use Sections 10--11
with the following checks, including when $L/\log n\to0$.
Write $\pi_0=p$ above or at $1/4$ and $\pi_0=1$ below, so that
$\pi_0\asymp p$. In the high-price case only classes where purchase
can help need consideration, and the central mass is $O(\pi_0)$
by Section 10. At low prices use the full unit mass.

For $H\le.09$ the tangent approximation error in Section 4 is bounded by
\[
 O_g(1/n)+O(L^2e^{-(.96^2/.9)L+O(L/\sqrt n)}).
\]
At high prices use the cutoff of Section 10.1 on the second term
in the range where that section uses it; below $.09n^2/\log n$
one may use Section 4 directly. This costs $O_g(1/n)+o(F)$.
For large batches the exponents $.46c^2/2$ at high prices and
$.63c^2/2$ at low prices exceed one by fixed margins.
The majority error outside $t_q$ is then $o(F)$ by the same split
at $1/2$ as in Section 10.1.

In the intermediate range the angular and sign tails are bounded
by probabilities, not by counting $h$ sites. Small centers cost at
most $t_q+O(\pi_0 n^{-.98}e^{-.14L})$ plus exponentially small
errors, using $M_0\le n$. For the shifted contour retain $m_j$
as in Section 10.1: even at $H=.63$,
$H[(z-y)^2-2y^2]\ge.08z^2$ for $z\ge100$, $0\le y\le3$
and $.09\le H\le.63$. The peak-weighted tail after integration
is $O(m_j\delta L^{-1/2}e^{-400L})$.
Use the same real-axis estimate and the Section 11 height cap
at low prices. Thus no conversion of a fixed exponential tail
into an arbitrary inverse power of $n$ is needed.
The degree margin uses $2n^{-.01}+16/L+3/n=o(1)$.
The smooth sign cutoff errors still use powers of $n$,
as do the bounds on $u_j$ and the Taylor remainders.
The spatial integrals are $O(\pi_0)$ since
$\delta^5/p\le L^5/(n^4 M_0)=o(1)$.
Consequently all fixed exponent margins times $\pi_0$ and powers
of $L$ cost $o(F)$.

For high prices the remaining term in Section 10.1 is
$O_g(pL^{-3/2}e^{-q/\cstar})=O_g(F)$.
For low prices the classification term is
$O_g(L^{-2}e^{-q/c_f})=O_g(F)$.
Here the site count in Section 11.2 still uses $v\asymp L/n$;
the remainders $L^8n^{-1.02}$ and $O(\delta^2)$ times the
unweighted bin bound are $o(F)$. In Section 11.3 the minority
estimate becomes
\[
 M\le C+t_q+e^{-.4L}+Me^{-.012L},
\]
so $M=O(\widehat C+t_q)$ throughout the class.
Take $m'=m-O(1)$ with $q\ge Q_p(m',T)$, giving
$y=(m'-kT)/L\ge.829$. For $t_q\le\widehat C$ the remaining term
is $O_g(L^{-3/2}e^{-m'})=O_g(F)$; otherwise $e^{-yL}\le t_q$.
This proves \eqref{scaledbound}. Appendix \ref{auditmix} gives a quantitative remainder and retains the local width.

Since $t_q\ge q/n\asymp\delta$, this gives $W_n=O_g(1+\Psi_n)$.
If $g'(0)=0$ and $g$ is positive on $(0,1]$, then
$\delta/t_q=(L/q)g(t_q)/t_q\to0$ by continuity and $t_q\to0$.
If $g'(0)>0$, use the stronger observation that the retained
range \eqref{range} is empty eventually:
$g(u_j)\ge c_g u_j\ge c_g n^{-.98}>10\delta$
for some $c_g>0$ by compactness and $L\le\log n$.
Only $O_g(t_q)+o(F)$ remains. A zero interval gives bounded $W_n$.
Thus $W_n/\Psi_n\to0$ in all cases.

\paragraph{Lower bound and simultaneous choices.}
For each problem with $q,\Psi_n\to\infty$ retain an infinite
subset with a single price range and maximizing branch.
At high prices the purchase term dominates eventually.
Include $\log(e+\Psi_n)$ among the requested sequences.
Visit the countably many problems in a schedule repeating each
infinitely often. At global stage $i$, first fix $\ell_i\ge i+10$
increasing, with $2/\ell_i<w_{i-1}/2$ after the first stage.
Then take an index of the current problem larger than all previous
indices, so far out that
\[
 \ell_i\le\log L,\qquad \Psi_n\ge i\ell_i^4,\qquad
 \min_{j\le i}B_n^{(j)}\ge i\ell_i^4,\qquad
 w_i=\ell_i L/n<1/(2\ell_i).
\]
Repeat finite lists if necessary. Also require $1<q/L<3$,
$v_i=(q+1)/n<1/4$ and, after the first visit, $v_i<q_{i-1}/n_{i-1}$, using the preceding global index. Each choice
imposes only finitely many eventual conditions for that problem.
Since $v_i/w_i\le4/\ell_i$, the ramps of Section 7 give one
admissible signal after discarding finitely many initial stages.
Indeed $v_i\to0$ since $q<3L\le3\log n$. On
$[w_i,2/\ell_i]$ all earlier ramps vanish and all terms from $i$
onward sum to $v_i$ by telescoping. At $w_i/2$ the value is
$v_{i+1}<q_i/n_i$. Thus even after all later choices
$w_i/2\le t_{q_i}\le w_i$, and the signal is positive at every
positive argument since $w_i\to0$. The truncated positive
support lies on the plateau. Take $x_0=\eps=1/\ell_i$.

For clarity, the normalized local gap is now calculated before
comparing it with the physical width $\delta$.
In the high-price calculation put
$b=L-\tfrac52\log L-(q+1)/\cstar=O(1)$.
The saddle, sign tail and mesh argument of Sections 7 and 10
uses $s=(q+1)/(\cstar L)\to1$.
The discarded counts relative to the main scale are
$O(\ell_i L^{3/2}e^{(s-HD^2)L})$ for a fixed large window radius
$D$ here unrelated to $D(q,C)$. The compact errors
$L^2\ell_i/n$ and $L\ell_i/n$ vanish.
The pre-mixture scale is
$S=\ell_i^{-2}L^{-3/2}e^{-sL}\asymp Le^{-L}/\ell_i^2$.
Thus $\delta/S=O(p\ell_i^2/\Psi_n)=o(1)$.
This replaces the earlier use of a diverging $b$.
The endpoint error is $o(p)$ since $p\ge1/n$ eventually, so the
retained fraction is asymptotic to $p$ and the resulting bound
is $\gtrsim F/\ell_i^2$.

At low prices the same peak-weighted truncations apply with
$M_0$ in the exponential factors of Section 12.
On the classification branch $(q+1)/L\to c_f$ and
$r_j^*/v_i\gtrsim n e^{-.08L}/(\ell_i L^{3/2})\to\infty$.
The band and the count mesh give
$\ell_i^{-3}L^{-2}e^{-(q+1)/c_f}\asymp F/\ell_i^3$.
On the purchase branch take
\[
 m'=\max_{k_0\le k\le1/2}\{(q+1)/d(k)+kT\}.
\]
Every $d(k)(m'-kT)$ is at least $q+1$, with equality at a
maximizer. Thus $Q_p(m',T)=q+1$. Recentring and
$\cstar\le d(k)\le d(1/2)$ give $m'=m+O(1)$, with either sign
of the shift allowed. In particular $(m'-kT)/L\ge.829$ eventually,
so the interior optimizer calculation of Section 11.3 applies.
Here we only need that clipping is inactive and $q/L>1.789$
eventually, not an exact ordering of $Q_p(m,T)$ and $Q_f$.
Pass to convergent parameters within each problem before scheduling.
The compact sign-tail parameters and positive beta integral give $\ell_i^{-2}L^{-3/2}e^{-m'}\asymp F/\ell_i^2$.
Here $C\ge e^{-.34L}$, so $\delta=o(C)$ and the mixture keeps a
fraction bounded below. In both constructions the restoration
cost $O(\delta)$ is negligible since $\ell_i^4/\Psi_n\to0$.
Since $F/w_i=\Psi_n/\ell_i$, the three branches give
$W_n\ge a\Psi_n/\ell_i^4$ eventually on the visits to each
problem, with $a>0$ allowed to depend on that problem.
For any fixed $j$ and visits $i\ge j$ this yields
$B_n^{(j)}W_n/\Psi_n\ge ai$.
In particular
$W_n(g)\ge\Psi_n/\log(e+\Psi_n)$ eventually there, so the
upper bound gives the logarithmic ratio in Theorem \ref{positiveall}.

\paragraph{Positive bounded parameters.}
Suppose $0<q_0\le q_n\le q_1<\infty$ on the selected set.
Then $\Psi_n\asymp N$ and $N\to\infty$ there.
For $g'(0)=0$ and $g$ positive on $(0,1]$, $nt_q\to\infty$,
so $W_n/\Psi_n\lesssim1/(nt_q)\to0$ by immediate prediction.
A zero interval is trivial. For $g'(0)>0$ take
$q'=3\log N$. The criterion at $q'$ is bounded since
$3>\cstar>c_f$. Applying Theorem \ref{all} along these indices
gives $W_n(g)=O_g(t_{q'}/t_q)=O_g(\log N)=o(N)$.

For the lower construction add $\log(e+\Psi_n)$ to the list as before.
Choose a sequence of positive integers $r\to\infty$ on this set
so slowly that $r\le\sqrt{\log N}$ and
$\min_{j\le r}B_n^{(j)}\ge e^{3r}$ eventually.
For example, take the largest admissible integer, ignoring a finite
initial segment. Such a choice diverges by testing each fixed integer.
Write $\Psi'_n$ for the factor at $q'=r$. Eventually $r\ge q_n$ and
\[
 1\ge\Psi'_n/\Psi_n
 \gtrsim_{q_0,q_1}\frac{e^{-r/c_f}}{r(1+r)^2}
 \ge e^{-2r}
\]
where the last comparison holds for sufficiently large $r$.
Since $\log\Psi_n=\log N+O(1)$ and $r\le\sqrt{\log N}$,
$\Psi'_n\to\infty$. Moreover $B_n^{(j)}\Psi'_n/\Psi_n\ge e^r\to\infty$
for every fixed $j$. Use these modified sequences in the preceding
construction at $q'=r$. Since the risk does not depend on $q$
and $t_q\le t_{q'}$, the products diverge for the original problem.
The added logarithm gives the required log ratio.
For a general sequence bounded away from zero, each selected
problem may first be restricted to a bounded subsequence or one
tending to infinity. All transformed problems enter the same schedule.
For the fixed-signal upper limit use this dichotomy on every subsequence.

Finally on any subsequence with bounded $\Psi_n$ use Theorem
\ref{all}. For bounded positive $q$, immediate prediction gives
$W_n\le N/(2q)$ eventually, while $D$ is bounded below by its
classification term. A subsequence contradicting the general upper
bound would therefore admit a further subsequence with both
$q\to\infty$ and $\Psi_n\to\infty$, already treated above.
\end{proof}

\paragraph{Examples.}
For $C=0$ and $q=\sqrt{\log n}$ one has
$\log\Psi_n=\log n-\sqrt{\log n}/c_f-\tfrac32\log\log n+o(1)$.
For $N=\sqrt n$ and $q=(\cstar/2)\log N$ one has
$\log\Psi_n=\tfrac12\log N-\tfrac52\log\log N+O(1)$.
Neither satisfies $|\log\Psi_n|=o(\log N)$. The logarithmic ratio is attainable
along subsequences in both cases with one signal. For fixed $q>0$ the factor is comparable
to $N$ when $N\to\infty$. Appendix \ref{tiny} treats positive parameters tending to zero.

\section{Completing the growth proof for all positive width parameters}\label{tiny}
The difficulty for $0<q\le1$ is that $\Psi_n\asymp np/q$ may
diverge even when $np\to0$, where $p=1-2C$. We first prove a
price-uniform version of the vanishing-risk assertion for positive
signals. It does not involve $q$.

\begin{lemma}\label{uniformprice}
If $g\in\mathcal G$ is positive on $(0,1]$, then
\[
 \lim_{d\to\infty}\sup_{0\le C<1/2}
 \frac{R_d^{(C)}(g)}{1-2C}=0 .
\]
\end{lemma}
\begin{proof}
Take $d\ge2$ and fix a batch and a moment class. If no prior
strictly prefers purchase, one immediate action works throughout.
Otherwise the perfect-information comparison for a buying prior
gives $\E|x|-|\E x|\ge1-p$. By the common first two moments,
every prior in the class satisfies
\[
 |\E x|\le p,\qquad \E(1-x^2)\le2p,\qquad
 \E x_\pm\ge(1-3p)/2 .
\]
The last bound uses $\E|x|\ge\E x^2$.
By Section 4 it suffices to bound the oscillation of the optimal
purchase loss on this class.

For any continuous $f$ with finite one-sided derivatives at both
endpoints, subtract the affine interpolant $a$ at $\pm1$.
Then $(f-a)/(1-x^2)$ extends continuously to the closed interval.
Approximate this quotient within $\varepsilon$ by a polynomial of
degree at most $d-2$ for large $d$. The oscillation of $\E f$
is at most $4p\varepsilon$ by moment matching.
This applies to $|x|$ and to the conditional loss of every pure
purchase rule for bounded $h$, since $g$ is $C^1$. For a fixed
finite range of $h$ use one degree for all these finitely many
functions. Taking the minimum preserves the oscillation bound.

For large $h$ write $J_h$ for the sum of minima in \eqref{buy}.
It is the least expected sign error weighted by $|x|$.
Let $e_h(t)$ be the probability of a majority error with fair
tie-breaking for $h$ signs of nonnegative mean $t$.
Put $b_h=e_h(g(1))$. We show uniformly over the class that
\[
 b_h-(3+4h)p b_h\ \le J_h\le b_h+p\,o_g(1)
 \qquad(h\to\infty).
\]
For the lower bound keep just $K=h$. The two sign masses before
observing $S$ are $A_\pm=\E[x_\pm |x|^{2h}]$,
each at least $(1-3p)/2-2hp$, since
$1-|x|^{2h}\le h(1-x^2)$. With equal weights the two conditional
sign laws have Bayes error at least $b_h$. Indeed, for any two
means $a,-b$ with $0\le a,b\le G=g(1)$, map each endpoint sign
$Y\in\{-1,1\}$ independently to a random sign of conditional mean
\[
 (a-b)/2+(a+b)Y/(2G).
\]
This is feasible since $|a-b|/2+(a+b)/(2G)\le1$ for $G\le1$.
It maps the means $\pm G$ to $a,-b$ respectively. First drawing
the pair of means from the product of the two conditional mixing
laws, once per batch, gives the same simulation for the mixtures.
No decision on the simulated batch improves on the endpoint Bayes
error, which is $b_h$ by symmetry and likelihood ordering.
Consequently $J_h\ge2\min(A_+,A_-)b_h$, also trivially if one
mass vanishes.

For the upper bound use majority throughout and put
$f_h(u)=u e_h(g(u))$, $0\le u\le1$. Then
\[
 \sup_{0\le u<1}\frac{|f_h(u)-b_h|}{1-u^2}\longrightarrow0 .
\]
On $[0,1/2]$ split at any small $\eta>0$: the first part costs
at most $\eta+b_h$ before division, and on $[\eta,1/2]$ use
$e_h(g(\eta))\le e^{-hg(\eta)^2/2}$. On $[1/2,1]$ both $e_h(t)$
and its derivative tend uniformly to zero for $t\ge g(1/2)$.
Indeed differentiating the binomial expectation in its success
probability gives $h$ times the expected first difference of the
tie-broken error function at a binomial count of size $h-1$.
The difference is bounded by one and supported within one of
$h/2$, an exponentially unlikely event uniformly here.
The chain rule and the mean value theorem now give the claim.
Integrating uses $\E(1-x^2)\le2p$. Since $hb_h\to0$, the
oscillation of $J_h$ divided by $p$ tends uniformly to zero.
First choose the large-batch cutoff and then the polynomial degree
for the remaining batches and $|x|$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem \ref{positiveall}]
The upper bound is in Theorem \ref{outside}. For $0<q\le1$
we have $D(q,C)\asymp1$ uniformly, by its classification term and
the trivial upper bound. On a set with $\Psi_n\to\infty$ one
has $p>0$ eventually. Since $t_q\ge q/n$,
\[
 \frac{W_n(g)}{\Psi_n}
 =\frac{R_{n-1}^{(C)}(g)}{p}\,
   \frac{q}{nt_q D(q,C)} .
\]
For signals positive away from zero, apply Lemma \ref{uniformprice}.
Otherwise $t_q$ is bounded below and the first factor is at most
$1/2$ by immediate prediction. Together with Theorem \ref{outside}
on $q>1$ this proves convergence to zero.

For the lower construction restrict each prescribed problem to
an infinite subset on which either $q>1$ or $0<q\le1$.
Leave the former unchanged. In the latter case set
\[
 m=\lceil n/q\rceil,\qquad q'=qm/n,\qquad C'=C .
\]
Pass to strictly increasing $m$ since $m\ge n$. Then
$1\le q'<1+q/n$, $q'/m=q/n$, and
\[
 \frac{\Psi'_m}{\Psi_n}=\frac{D(q',C)}{D(q,C)}\asymp1,\qquad
 t^{(m)}_{q'}=t^{(n)}_q,\qquad
 R_{m-1}^{(C)}(g)\le R_{n-1}^{(C)}(g).
\]
An $m-1$ moment rule may ignore the extra moments at each
batch size, while the oracle is unchanged. Thus $W_n(g)\ge W'_m(g)$.
More explicitly, $D$ is nonincreasing in its first argument and
$q'<2$, so for $p>0$,
\[
 0<e^{-2/c_f}/9\le D(q',C)/D(q,C)\le1,\qquad
 \frac{B_n W_n}{\Psi_n}\ge
 \frac{e^{-2/c_f}}9\,\frac{B_n W'_m}{\Psi'_m}.
\]
This uses only the classification term at $q'$ and $D(q,C)\le1$.
Choose the increasing indices separately for each problem, so
collisions across problems do not identify their prices or requests. Carry each requested sequence
to the new indices without changing its values. If necessary extend
to unused indices by $q'=1$, $C'=0$ and restrict the conclusion
to the selected set. Theorem \ref{outside} applied simultaneously
to the transformed problems gives one signal. The product divergence
transfers by the bounded factor above. Since
$\log\Psi'_m=\log\Psi_n+O(1)$, the log ratio transfers by the
same lower bound and $W_n=O_g(1+\Psi_n)$.
\end{proof}

For example take $p=n^{-2}$ and $q=n^{-3}$. Then $N=n^{-1}\to0$
but $\Psi_n\asymp n^2$. Each fixed signal has $W_n=o(n^2)$,
yet one signal has $\limsup \log(1+W_n)/\log n=2$.
This concerns the ratio: the absolute risk is at most $1/(2n^2)$.
The case $q=0$ remains governed by Theorem \ref{all}, since the
normalizing factor and the ratio need not be defined there.

\clearpage
\section{Why a countable set of signals cannot test all sequences}\label{testfamily}
Theorem \ref{positiveall} allows a countable
list of problems to be specified before the witness signal is chosen.
We give a counterexample to reversing that order. Write
$t_n(g,q)=\max\{u\in[0,1]:g(u)\le q/n\}$ to display the degree.

\begin{theorem}\label{nolist}
Fix $C=1/4$. For every countable family $(g_i)_{i\ge1}$ in
$\mathcal G$ there is a positive sequence $q_n$ with
$q_n\asymp\log n$ such that
\[
 \sup_{n\ge3}\frac{R_{n-1}^{(C)}(g_i)}{t_n(g_i,q_n)}<\infty
 \quad\text{for each }i,\qquad
 \limsup_{n\to\infty}\Psi_n=\infty .
\]
Thus testing just this family would give an incorrect answer to the
all-signal question in Theorem \ref{all}.
\end{theorem}

\begin{proof}
For large $n$ let $Q_n=\cstar(\log n-\tfrac52\log\log n)$.
Theorem \ref{threshold} bounds each ratio at $Q_n$ by a constant
depending on $i$. Put $n_j=4^j$. For a common sufficiently large $j_0$,
$Q_{n_j}\ge1$ and $Q_{n_{j+1}}\le2Q_{n_j}$ for all $j\ge j_0$.
Consequently, with $u_{ij}=t_{n_j}(g_i,Q_{n_j})$,
\[
 4^{-j}\le u_{ij}\le1,\qquad
 u_{i,j+1}\le t_{n_j}(g_i,Q_{n_j}/2)\le u_{ij}.
\]
The first bound uses $g_i(u)\le u$, and the second compares the
actual levels after division by $n_j$.

Call $j$ bad for $i$ if
$\log_4(u_{ij}/u_{i,j+1})>2^{i+1}$.
The increments are nonnegative, and their sum from $j_0$ to $J$
is at most $J+1$ by telescoping. Thus the number of indices bad
for at least one signal is at most
\[
 (J+1)\sum_{i=1}^\infty 2^{-i-1}=(J+1)/2 .
\]
There are infinitely many indices good for all signals at once.
Set $q_{n_j}=Q_{n_j}/2$ on those indices and $q_n=Q_n$ elsewhere,
using arbitrary positive initial values. For each fixed $i$ the
width loses at most a factor $4^{2^{i+1}}$. The risk itself does not
depend on $q_n$, proving the first assertion. On the selected indices
the deficit in Theorem \ref{threshold} equals
$(\log n-\tfrac52\log\log n)/2$, and
$\Psi_n\asymp n^{1/2}(\log n)^{-5/4}$ by the fixed price formula.
\end{proof}

In particular some signal outside the list must have unbounded
ratio for this sequence. This is consistent with Theorem
\ref{positiveall}: the sequence here is chosen after the list of
signals, and the bounds on that list need not be uniform.

\clearpage
\section{Mixture weights and a quantitative two-scale bound}\label{auditmix}

\paragraph{Capped components.}
Fix one cell, with component weights $\lambda_i>0$ summing to one.
Write $u_i,w_i$ for the two nonnegative sign weights and $M_i$
for a nonnegative mass. Bars denote averages with these same
$\lambda_i$. Predict the sign with larger average weight, breaking ties either way. The component excess $d_i$ is $(w_i-u_i)_+$
for a positive prediction and $(u_i-w_i)_+$ otherwise.

\begin{lemma}\label{cell}
Suppose the positive side of component $i$ is either capped, with
$u_i+\bar u\le B_+(M_i+\bar M)$, or uncapped, with
$|u_i-\bar u|\le\eta(u_i+\bar u)+e$. Impose the analogous condition
on $w_i$ with $B_-$. Here $B_\pm,e\ge0$ and $0\le\eta<1$.
Assign components having at least one cap to a capped side,
choosing the side opposite the prediction if both are capped.
Let $I_+$ denote those assigned positive. Put
$r=\sum_{i\in I_+}\lambda_i$ and $K=(1+\eta)/(1-\eta)$. Then
\[
 \sum_{i\in I_+}\lambda_i d_i
 \le \min\left\{\bar u,\bar w,\,
 K(1+r)B_+\bar M+\frac{re}{1-\eta}\right\}.
\]
The reflected assertion holds for negative assignments.
\end{lemma}
\begin{proof}
The total excess is $\min(\bar u,\bar w)-\sum_i\lambda_i\min(u_i,w_i)$.
All summands in the excess are nonnegative. For the third bound,
if predicting negative use $d_i\le u_i$. If predicting positive
and $i\in I_+$, the negative side must be uncapped, so
$d_i\le w_i\le K\bar w+e/(1-\eta)\le K\bar u+e/(1-\eta)$.
In both cases use the positive cap and sum, noting that
$\sum_{i\in I_+}\lambda_i M_i\le\bar M$.
\end{proof}

In Section 11 take $M_i$ from Section 6 with just the component
measure. Linearity gives $M_i+\bar M$ for the pair.
The local likelihood comparison gives
$B_\pm=C_g u_j e^{-.95R_0 L}p_\pm(l)$ and
$\bar w\lesssim_g u_j\bar M p_-(l)$, with the reflected bound for
$\bar u$. Here $e=O_g(n^{-10})$ and one may take $\eta\le1/3$
eventually, uniformly in the component and mixture.
Use $\min(a+b,c)\le\min(a,c)+b$ before \eqref{tilt}.
The additive term is summed over cells only, with no factor
depending on the number of priors or the smallest mixing weight.

For example take weights $\lambda,1-\lambda$ with $0<\lambda<1/4$,
sign pairs $(t,0),(0,2\lambda t/(1-\lambda))$ and masses
$1,2\lambda t/(1-\lambda)$, where $0<t<1/4$.
Both sides may be capped for both components with $B_+=B_-=1$.
The prediction is negative. The first component has excess $t$,
whereas $\min(\bar u,\bar w)=\lambda t$.
Thus applying the mixture minimum to that component alone loses
a factor $1/\lambda$. This example concerns only the finite inequality; no realization by moment-matched priors is required.

\paragraph{Uncapped components.}
Before summing over the sign count, fix the references and the
larger error coefficient for each component and magnitude count.
At a disagreement write $U=u_i+\bar u$, $W=w_i+\bar w$.
If $U+W>n^{-8}$ and both errors use coefficient at most $\eta_j$,
set $\epsilon=\eta_j+2e n^8$. Opposite weak preferences give
\[
 |U-W|\le |u_i-\bar u|+|w_i-\bar w|\le\epsilon(U+W),
 \qquad d_i\le\epsilon(U+W).
\]
For $\epsilon\le1/2$ this gives $d_i\le4\epsilon\min(U,W)$
and $|\log(U/W)|\le2\operatorname{arctanh}\epsilon$.
The odds growth in Section 11.2 therefore bounds the number of
such sites by $1+\operatorname{arctanh}(\epsilon)/
\operatorname{arctanh}(v/2)$. The discarded cells cost at most
$O(n^4 n^{-8})$ in total. The squared spatial factors can be
summed separately for each component and each reference sign by
Appendix \ref{bins}, then averaged using
$\sum_i\lambda_i(M_i+\bar M)=2\bar M$ at each magnitude.
This does not require common references across components.

\paragraph{Keeping the width in Appendix \ref{rescale}.}
Use the scale $L=\log(q/D(q,C))$, $M_0=e^L\le N\le n$,
$\delta=L/n$, $F=pLe^{-L}=\delta\Psi_n$ on sequences where
$q\to\infty$ and $\Psi_n\to\infty$. Put $U_*=t_{10L}$.
Then for every fixed admissible signal
\begin{equation}\label{retained}
 R_{n-1}^{(C)}(g)\lesssim_g
 t_q+F\left(\sqrt{U_*}+e^{-L/5000}\right).
\end{equation}
Indeed, for a positive zero interval the first term suffices.
At high prices retain $u_j\le U_*$ in the main term of Section 10.1,
giving $O_g(U_* pL^{-3/2}e^{-q/\cstar})$.
At low prices the classification term of Section 11.2 gains $U_*$
in exactly the same way. For purchase, with the sign restrictions
of Section 11.3, put $S_\pm=\sum_j E_j u_j M_j^\pm$ on the
uncapped range $R\ge.04$, using a fixed reference per bin and sign
for the error being summed. Appendix \ref{bins} gives
\[
 S_\pm\lesssim U_*/\sqrt L,\qquad
 \min(S_+,S_-)\lesssim_g(\widehat C+t_q)/\sqrt L .
\]
The first bound uses the unrestricted mass. The second uses the
minority first moment and $t_q\gtrsim\delta$. Each orientation
of the H\"older product is bounded by a constant times
$L^{-1/2}U_*^{1-k}(\widehat C+t_q)^k$ since $k\le1/2$.
For $t_q\le\widehat C$ this gains $U_*^{1-k}\le\sqrt{U_*}$
in the main bound of Appendix \ref{rescale}. Otherwise the term
is absorbed by $t_q$. The bin estimates apply since $L\le\log n$.

Here are explicit margins for the terms discarded in this argument.
The unweighted small-$R$ purchase sum needs special care.
At the fixed height $y\ge.829$ in Section 11.3 the derivative in
$R$ of the height expression minus $kR$ on $0\le R\le.06$ is at most
\[
 \frac2\pi\arctan\left(\frac{\sqrt{.06/(2\cdot.09)}}{.829}\right)-k_0
 < -.03 .
\]
Indeed the angle term is below $.39$ and $k_0>.42$.
Comparison with $.06$ thus gains at least $.0006$ in the exponent
for $R\le.04$. The extra factor $L$ from the spatial sum is absorbed since
\[
 L e^{-.0006L}\le(2500/e)e^{-L/5000}
\]
by maximizing $L e^{-.0004L}$. If $t_q>\widehat C$ one can instead use
$y-.34\ge.489$. For the other local terms the margins in Sections
6 and 11 are larger: capped exponents exceed $1.04$ and
the small-$R$ classification exponent exceeds $1.15$.
For the high-price intermediate range use $c\ge2.09$ eventually,
$B>.19$ and $s\to1$, so the $B/4$ gain above $3B$ suffices.

The small-batch exponential rate is $.96^2/.9$ and the two
large-batch rates are at least $.46(2.09)^2/2$ and
$.63(1.789)^2/2$, all greater than $1.004$.
The central mass multiplier $\pi_0$ of Appendix \ref{rescale}
is at most $2p$. Hence a fixed power of $L$ times
$\pi_0 e^{-(1+.0006)L}$ is $O(F e^{-L/5000})$.
The small-center remainder divided by $F$ is
$O(n^{-.98}e^{.86L}/L)=O(e^{-.12L}/L)$.
Angular and sign tails use the probability estimates of Section 10,
including the peak factor on the shifted contour.
Finally $1/n=O(t_q)$, and the Taylor, cutoff and discarded-cell
terms bounded by fixed powers of $L$ times $n^{-1-.02}$ or smaller
are $O(t_q)$. This proves \eqref{retained}.
The displayed exponential controls the remainder in the chosen
scale and is not a signal-independent rate for $W_n/\Psi_n$.

\clearpage
\section{An explicit classification lower coefficient}\label{tentcoef}

Use the subsequence, signal, and parameters of Section 12.1, with
$S_n=x_0\eps^2 L^{-2}n^{-c/c_f}=\delta\ell^2$.
In the following constant evaluate $A,\omega,C_V$ at $c=c_f$,
so $y=1/2$. Then
\[
 \liminf_n\ \inf_{0\le C\le1/4}
 \frac{R_{n-1}^{(C)}(g)}{(1-2C)S_n}
 \ \ge\ K_f,\qquad
 K_f=\frac{C_V^2}{8\pi c_f}
 \int_{\R}\frac{\cos^2(\omega r)}{\cosh(Ar)^{1+b}}\,dr>0 .
\]
This is a witness bound, with no claim of an optimal constant.

\paragraph{Summing the disagreement band.}
First use the truncated, unnormalized weights on $|r|\le B_0$ for
arbitrary fixed $B_0>0$. Set $\lambda=\eps L^{-1/2}n^{-(P-R)}$,
$u=|V_j|/U_j$ and $t=\log[U_jp_+(l)/(W_jp_-(l))]$.
By \eqref{atoms} and \eqref{saddle},
$u/\lambda=C_V|\cos(\omega r)|/\cosh(Ar)+o(1)$ uniformly.
In particular $u=O(\lambda)$ and $v=o(\lambda)$.
The cell gap is $U_jp_+(l)(u-|1-e^{-t}|)_+/2$.
The $t$ lattice has step $s_v=4\operatorname{arctanh}v$.
Its endpoints bracket the support since $hv\asymp n$ and
$\log(U_j/W_j)=O(L)$. On the support $|t|=O(\lambda)$, and
\[
 p_+(l)=\frac{2n^{-D}}{\sqrt{2\pi h}}
 \big[\cosh(Ar)^{-b}+o(1)\big].
\]
Indeed the tail calculation of Section 7.3 uses
$z'=\log\cosh(Ar)-t+o(1)$ and
$(Hc-R/(2c))/(2Hc)=b$. No tail summation is needed here.

For any lattice offset, the sum of $(u-|1-e^{-t}|)_+$ times
$s_v$ equals $u^2+O(u^4+s_v u)$. Its integral is
$\int_{-u}^u(u-|z|)/(1-z)\,dz$ by $z=1-e^{-t}$, and its total
variation is $2u$. Thus the error is $o(\lambda^2)$ even at a zero
of the leading cosine. Multiplying by $U_j n^{-D}/\sqrt{2\pi h}$
and dividing by $s_v$, then using the mesh density
$\sqrt{2H/(\pi L)}$ of Section 7.3 and $2P-R+D=c/c_f$, gives
the window gap divided by $S_n$ tending to
\[
 \frac{C_V^2}{4\pi c_f}
 \int_{-B_0}^{B_0}\frac{\cos^2(\omega r)}{\cosh(Ar)^{1+b}}\,dr .
\]

\paragraph{Restoring the decision to buy.}
Restoration costs $O(\delta)=o(S_n)$ and the common mass tends to two.
Mix the original normalized priors with the symmetric endpoint law
using endpoint fraction $\alpha=2C+\sqrt{x_0}$. Their first absolute
moments before mixing are $O(x_0)$. Immediate loss after mixing is
$1/2-O(x_0)$, while majority after purchase costs at most
$C+(1-\alpha)/2+O(x_0)+O(e^{-h g(1)^2/2})$.
Thus both priors and their average buy for all large indices.
Endpoints miss the window, so the gap retains the factor $1-\alpha$.
The average excess of any common policy dominates the Bayes gap.
All other cell gaps are nonnegative. Letting $B_0$ increase after
taking the lower limit proves the bound.

\clearpage
\section{Local price scaling and a matching subsequence}\label{localprice}
In Appendix \ref{rescale} suppose both $q$ and $\Psi_n$ tend to
infinity on the index set under consideration. Use its $L,\delta,F,p$
and write $U=t_{10L}$. Extend the formula for $D(q,z)$ to
$0\le z\le1$ without changing the actual price in $p$. Put
\[
 Z(u)=\min(1,C/u),\qquad
 J(u)=p(L/q)\,uD(q,Z(u)),\quad 0<u\le1.
\]
The rescaled price occurs only inside the exponential estimate.

\begin{theorem}\label{localpricebound}
Every fixed $g\in\mathcal G$ satisfies
\[
 R_{n-1}^{(C)}(g)\lesssim_g t_q+J(U)+F e^{-L/5000}.
\]
For each such index set there are one fixed admissible signal,
positive on $(0,1]$, and a subsequence on which
\[
 R_{n-1}^{(C)}(g)\asymp_g J(U),\qquad
 t_q+Fe^{-L/5000}=o(J(U)).
\]
\end{theorem}

\begin{proof}
For $a\ge1$, monotonicity and $k\le1/2$ imply
$D(q,\min(1,az))\le\sqrt a\,D(q,z)$. Thus
$uF\le J(u)\le\sqrt u F$, and changing $u$ by a bounded factor
changes $J$ by a bounded factor. For $C\ge1/4$ the high-price
estimate in Appendix \ref{auditmix} already gives the upper bound.

\paragraph{Low-price upper bound.}
Assume $C<1/4$, hence $p>1/2$. Retain the classification factor
$U$ from Appendix \ref{auditmix}. Its contribution
$U L^{-2}e^{-q/c_f}$ is $O(J(U))$ since $q\asymp L$.
For purchase take any $k\in[k_0,1/2]$ and $y=q/(Ld(k))>.835$
eventually. The fixed-height inequality \eqref{singleheight}
holds for each such choice. The small-$R$ margin in Appendix
\ref{auditmix} is uniform here as it only uses $y\ge.829$ and
$k\ge k_0$. In the minority bound of Appendix \ref{rescale}
keep $C+t_q+e^{-.4L}$ before clipping, absorbing $Me^{-.012L}$
and $O(1/n)$. In the two spatial sums of Appendix \ref{auditmix}
both masses contribute at most $O(U/\sqrt L)$, and the smaller
one also admits the minority bound divided by $\sqrt L$.
Assigning the smaller exponent $k$ to the smaller mass gives
the larger product. Thus the term to bound is at most a constant
times
\[
 L^{-3/2}e^{-yL} U^{1-k}
 \left(\min(U,C)^k+t_q^k+e^{-.4kL}\right).
\]
The second summand costs $O(t_q+e^{-1.4L})$ by Young's inequality,
since $y/(1-k)>1.4$. For the third $y+.4k>1.003$.
For the first take the minimizer in $D(q,Z(U))$ of the purchase
expression, with any $k$ when $C=0$. This gives $O(J(U))$.
The other errors are covered by Appendix \ref{auditmix}.

\paragraph{An intermediate power.}
For example take $q=\sqrt{\log n}$ and $C=e^{-q/10}$.
Along the constructed subsequence let $k_a$ maximize
$1/d(k)+ak$ at $a=1/10$. Then
\[
 J(U)/F\sim U^{1-k_a}.
\]
Indeed the purchase term dominates at both prices since
$1/\cstar+.05<1/c_f$, and $\log(1/U)=O(\log\log L)$.
The maximum as a function of $a$ has derivative $k_a$ and bounded
second derivative locally: the optimizer is interior and
$(z/d)'=(z'-z^2)/d>0$ by Section 9.
Replacing $a$ by $a-\log(1/U)/q$ in that maximum and multiplying
by $q$ gives the claim with logarithmic error
$O(\log^2(1/U)/q)=o(1)$. This equivalence concerns $J$, while the
risk comparison remains up to constant factors.

\clearpage
\paragraph{Choosing the plateaus.}
Use the construction of Appendix \ref{rescale}, with the following
choices at successive stages $i$. Start with a sufficiently large
$\ell_1$ and put $\ell_i=8/w_{i-1}$ thereafter.
With $\ell=\ell_i$ fixed choose a later index so that
$\ell\le\log L$, $\Psi_n\ge i\ell^4$,
$w_i=\ell\delta<1/(2\ell)$ and $v_i=(q+1)/n$ decreases strictly.
Require $10\delta<v_{i-1}$ after the first stage. All choices
are possible since $L\le\log n$ eventually. Put $x_0=1/\ell$.
Section 7 gives $t_q\le w_i$ and
$2x_0\le U\le w_{i-1}=8x_0$ after the first stage.
Hence $J(U)\asymp J(x_0)$, and $J(x_0)\ge x_0 F$ dominates
both $w_i$ and $Fe^{-L/5000}$ by diverging factors.

\paragraph{Keeping a fixed perturbation.}
In Section 7.1 replace the multiplier $\eps$ of the added measure
by a sufficiently small fixed $\eta>0$, retaining $x_0=1/\ell$.
The frequency cancellation is unchanged. Total masses remain bounded
above and away from zero in the constructions below. Truncation now
costs $O(\ell\delta)=o(J(x_0))$ by the same kernel tail.
The signed estimate of Appendix \ref{audit} is linear in the
multiplier, so after division by $\eta$ it is unchanged.
With $r=n(\theta_j-\theta_0)$, $W_j$ for unit negative mass,
and the exponents on scale $L$, on every fixed compact window
\[
 e^{RL}U_j/W_j=\cosh(Ar)+O_{B_0}(\eta)+o(1),
 \qquad |r|\le B_0 .
\]
Indeed $2Hz^2+F_R(z)\ge R$ bounds the common added part as
in \eqref{atoms}. The atom lower bound throughout the full
window holds independently of $\eta$ since the addition is
nonnegative for every interpolation parameter.

\paragraph{Classification.}
If classification realizes $D(q,Z(x_0))$, then $Z(x_0)\to0$
along these indices, since any fixed positive price eventually
favors the purchase term. Here $q/c_f=L-3\log L+O(1)$:
the classification term must also realize $D(q,C)$.
Use Section 12.1 with $c=(q+1)/L$.
On $|r|\le1/4$ the common weight remains comparable to
$x_0m_j e^{-RL}$ and the cosine stays positive.
The relative perturbation divided by $v_i$ is at least a
constant times $\eta n e^{-.08L}/L^{3/2}\to\infty$.
The same band argument gives a gap of order at least
\[
 x_0\eta^2 L^{-2}e^{-(q+1)/c_f}\asymp J(x_0).
\]
The endpoint mixture of Section 12.1 applies since $C<1/4$
eventually and the original absolute first moments are $O(x_0)$.

\clearpage
\paragraph{Purchase.}
Otherwise set $T=\log(1/Z(x_0))$. We have $T<.34L$ eventually:
at $T\ge.34L$ the choice $k=1/2$ makes the purchase term
exponentially smaller than classification, by $q/L\ge1.789$
and $1.789/d(1/2)+.17>1$.
Put $c=(q+1)/L$ and choose $k$ maximizing
\[
 m'=\max_{k_0\le j\le1/2}\{(q+1)/d(j)+jT\}.
\]
Then $m'=L-\tfrac52\log L+O(1+\log\ell)$ since
$1\le D(q,Z(x_0))/D(q,C)\le\sqrt\ell$ and adding one to $q$
changes the maximum by a bounded amount. The optimizer satisfies
$z(k)=T/(m'-kT)$ with $z=d'/d$ as in Section 9:
the derivative is nonnegative at $k_0$ and negative at $1/2$
since $z(1/2)>.34/.835$. Here $z(1/2)=\pi/(4+\pi)$ and $z(k_0)=0$. At $T=0$ take $k=k_0$.
Use $y=c/d(k)$ and $H=\pi/(8yU_k)$.
The identities in Section 12.2 apply, including
$P+\mu_0^2/(2H)=m'/L$. The parameters stay in compact positive
ranges with $P-R$ bounded away from zero.

Use negative mass $Z(x_0)/4$. In the sign tail this gives
$(R-T/L)L-\log(4\cosh(Ar))+O_{B_0}(\eta)+o(1)$ for the log
ratio on $|r|\le B_0$. Divide the truncated purchase gap before
normalization by
\[
 S=x_0\eta L^{-3/2}e^{-m'}\asymp J(x_0)/p .
\]
On a fixed compact window its integral differs from the corresponding
part of \eqref{gap} with factor $4^{-k}$ and $\kappa=k$ by
$O_{B_0}(\eta)+o(1)$, by the sign-tail estimate and the mean value
theorem. The full limiting integral is bounded below uniformly
by positivity of the beta integral and compactness.
The normalized tails inside the full window have envelope
$C_1 e^{-A(k-\rho)|r|}$ independent of $\eta$ by the atom lower
bound and linearity of the signed estimate. Outside the full window
the cost is $O(x_0 e^{-HD_1^2L})=o(S)$ for fixed large radius
$D_1$ and fixed $\eta$. Choose $B_0$ large first, then $\eta$
small, then take large indices. This gives a positive gap
$\gtrsim S$ after normalization and restoration, since also
$1/n=o(S)$.

The negative first moment is at most $x_0 Z(x_0)/4+O(\ell\delta)$,
hence at most $C/4+o(C)$ as $C\ge x_0e^{-.34L}$.
Thus the average purchase disadvantage lies between $C/2$ and $C$.
To see the scale in the last comparison, $x_0\ge1/\log L$,
$\delta\le Le^{-L}$ and $\ell\le\log L$.
The endpoint error is $o(p)$ since $p\ge1/n$ eventually.
The mixture of Section 7.4 therefore retains a fraction comparable
to $p$ and its extra error is at most
$O(p)[O(\ell\delta)+(2x_0)^{2h}]=o(pS)$.
This gives regret $\gtrsim pS\asymp J(x_0)$ as required.
\end{proof}

\clearpage
\section{A uniform coefficient for the local lower bound}\label{uniformcoef}
In the construction of Appendix \ref{localprice} we can take
$\eta=1$. We quantify both branches using the same signal.
All limits in this appendix are along the selected subsequence.

\begin{corollary}\label{localcoef}
With the notation of Theorem \ref{localpricebound}, its witness
can be chosen so that
\[
 \liminf_n R_{n-1}^{(C)}(g)/J(U)\ \ge\ 3\cdot10^{-5}.
\]
This is a conservative lower coefficient, with no uniform assertion
about the first index at which an estimate holds.
\end{corollary}

\begin{proof}
Write $T_a$ for the scaled atom displacement, $A=4HT_a$,
$\omega=4Hy$, $f(z)=(\sin(z/2)/(z/2))^2$. For $0<\eta\le1$ put
\[
 B_\eta(r)=\cosh(Ar)+\frac{\eta}{2\pi}
 \int_{-T_a}^{T_a}f(z)e^{4Hrz}\,dz .
\]
Uniformly on compact $r$ intervals before normalization,
$e^{RL}U_j/W_j=B_\eta(r)+o(1)$, with $W_j$ still the
unit negative weight. Indeed on scaling $t=\delta z$ the common
addition in Section 7.2 has exponential factor
\[
 \exp\{-L(2Hz^2+F_R(z)-R)+4Hrz\}.
\]
The coefficient of $-L$ vanishes on $[-T_a,T_a]$ and grows at
least linearly in distance beyond it. On any sufficiently large
fixed window the remaining kernel factor converges uniformly to
$f(z)$, since $\delta/x_0\to0$. The complement is negligible by
the real likelihood bound of Section 7.2, taking the window radius
large before passing to the limit. The signed part is still given
by Appendix \ref{audit}. In particular it is $o(U_j)$ on compact
windows since $P-R$ stays positive.

\paragraph{A cosine integral without a smallness assumption.}
On the purchase branch write $X=X_k$, $\lambda=1/X$ so
$T_a=yX$, $\omega/A=\lambda$. Here $.42<k\le1/2$,
$.77<X\le1$, $.835<y<1.03$ eventually, by Section 9 and
Appendix \ref{localprice}. Also $A=\pi X/(2U_k)<1$.
We claim
\[
 I_\eta=\int_{\R}\cos(\omega r) B_\eta(r)^{-k}\,dr>.05 .
\]
For $s>0$ let $G_s(\lambda)$ be the integral on $[0,\infty)$
of $\cos(\lambda t)\cosh(t)^{-s}$. Differentiating the weight
twice and integrating by parts gives
\[
 (s^2+\lambda^2)G_s(\lambda)=s(s+1)G_{s+2}(\lambda).
\]
The ratio $G_s(\lambda)/G_s(0)$ tends to one as $s\to\infty$:
outside any fixed interval $[0,a]$ the mass relative to $[0,a/2]$
decays exponentially by factoring off $\cosh(t)^{-1}$.
\clearpage
Iterate the recurrence, separating the first factor.
Since $G_k(0)\ge1/k$ and $\log(1+x)\le x$,
\[
 G_k(\lambda)\ge
 \frac{k}{k^2+\lambda^2}
 \exp\left\{-\lambda^2\sum_{j\ge1}(k+2j)^{-2}\right\}
 >.44 k X^2 .
\]
Indeed convexity bounds the sum by the integral starting at $1/2$,
namely $1/[2(1+k)]$. Thus the exponential exceeds $.55$ and
$1+k^2 X^2\le1.25$.

For $t=Ar\ge0$ write $B_\eta(t/A)=\cosh(t)(1+h(t))$.
By symmetry $h$ is a positive mixture of
$\cosh(ut)/\cosh(t)$ for $0\le u\le1$, hence nonincreasing,
with $h(0)\le\eta T_a/\pi$. The difference
$\cosh(t)^{-k}[1-(1+h(t))^{-k}]$ is therefore nonnegative
and nonincreasing to zero. Integration against $\cos(\lambda t)$
costs at most its initial value divided by $\lambda$, by integration
by parts. This is at most $k\eta yX^2/\pi<.33kX^2$.
Consequently $I_\eta>(2/A)(.44-.33)kX^2>.05$.

\paragraph{Purchase coefficient.}
Now take $\eta=1$. With $S$ from Appendix \ref{localprice}, the
truncated gap before normalization, divided by $S$, equals
\[
 2\sqrt{2H/\pi}\, C_V C_S 4^{-k} I_1+o(1)
 =\frac{C_V4^{-k} I_1}{\pi k c}+o(1).
\]
Indeed the compact sign-tail shift is $\log(4B_1(r))+o(1)$
in the notation of Section 7.3. The integrable envelope and outer
window estimate of Appendix \ref{localprice} are unchanged.
This argument allows moving parameters by compactness.
Since $G''(0)\le4H$ in \eqref{saddle} (the Poisson convolution
has a maximum at zero), $H<.31$ and $y<1.03$ give
$C_V\ge e^{-y}/\sqrt{8\pi H}>.12$. Thus the coefficient exceeds
$.00087$ using $c<2.14$. The full common mass is at most $9/4$
by the unit mass of the kernel and exact cancellation.
Restoration costs $o(S)$, including the $O(1/n)$ oscillation.

The retained fraction in Section 7.4 is $(1+o(1))p$:
the local information value is $O(x_0)$, the endpoint error is
$o(p)$, and the denominator tends to $1/2$.
Thus the two initial actions give a worst excess at least
$(.00087/9-o(1))pS$ after the mixing error.
Increasing $q$ by one in the maximum defining $m'$ increases it by
at most $1/\cstar$. Hence
\[
 \frac{pS}{J(x_0)}\ge
 \frac{q(1+q)^{3/2}}{L^{5/2}}e^{-1/\cstar}>2.5 .
\]
As $J(U)\le8J(x_0)$, the resulting lower limit is at least
$.00087(2.5)/72=29/960000>3\cdot10^{-5}$.
\clearpage
\paragraph{Classification coefficient.}
Put $S_f=x_0 L^{-2}e^{-(q+1)/c_f}$. On $|r|\le1/4$ apply
Appendix \ref{tentcoef} with the relative scale
$L^{-1/2}e^{-(P-R)L}$ and the common profile $B_1$ in place of
$\cosh(Ar)$. The relative perturbation divided by this scale is
$C_V|\cos(\omega r)|/B_1(r)+o(1)$, and the sign mass gains the
factor $B_1(r)^{-b}$ by the same lattice calculation.
The truncated window gap before normalization divided by $S_f$
therefore tends to
\[
 \frac{C_V^2}{4\pi c_f}
 \int_{-1/4}^{1/4}\frac{\cos^2(\omega r)}{B_1(r)^{1+b}}\,dr ,
\]
where parameters on the right are evaluated at $c=c_f$.
Here $y=1/2$, $.367<b<.368$, $1.8<X_{(1+b)/2}<2$,
$T_a<1$, $H<.44$, $\omega<1$ and $A<\pi/2$.
It follows that $C_V>.18$ and
\[
 B_1(r)\le(1+1/\pi)\cosh(\pi/8)<1.5,\qquad
 \cos^2(\omega r)>.9 .
\]
The integral exceeds $.2$. The common mass is at most three.
Restoration costs $o(S_f)$ by Appendix \ref{localprice}, and the
endpoint mixture of Appendix \ref{tentcoef} retains a fraction
$p-o(1)$, with $p\to1$. Since $q/L\to c_f$,
\[
 pS_f/J(x_0)\longrightarrow c_f^3 e^{-1/c_f}>3 .
\]
Using $J(U)\le8J(x_0)$ again gives a lower limit at least
$.18^2(.2)/(32\pi c_f)>3\cdot10^{-5}$.
Both estimates are independent of the selected indices, so
alternation of the branches does not affect the result.
\end{proof}

\paragraph{Checking the numerical margins.}
For reproducibility, $3.1415926<\pi<3.1415927$ suffices.
In the two derivative tests of Section 9, substituting the endpoints
of $(.42806,.42808)$ for $k_0$ and $(.36739,.36740)$ for $b$
gives negative and positive residuals, respectively, with the
trigonometric term taken first. These signs follow by bracketing
sine and cosine by their first ten and eleven alternating terms.
Substitution gives $2.09<\cstar$, $1.789<c_f<1.8$.
The lower bounds involving $e^{-x}$ above follow by truncating
its Taylor series after degree 13. For instance
$e^{-1/(2(1+.42)(.77)^2)}>.55$.
The cosine-integral estimate before rounding is bounded below by
$2(.11)(.42)(.77)^2=.05478396$.
No quadrature is required for the corollary.

\end{document}